\documentclass[11pt,a4paper]{amsart}
\newcommand{\topic}{Qubit normal forms}
\newcommand{\romanid}{IV}
\newcommand{\papertitle}{qPCP \unichar{8660} qPCP(2,3) \unichar{8660} qPCP(3,2)}
\usepackage{amssymb,mathtools}
\ifdefined\pdfglyphtounicode
  \input{glyphtounicode-cmr.tex}
\fi
\usepackage{microtype,booktabs,tabularx,capt-of,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[hidelinks,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={\papertitle},pdfauthor={Leoveanu-Condrei Claudiu},
  pdfsubject={Gap amplification for local Hamiltonians: \topic},
  pdfdisplaydoctitle=true
}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\calclayout
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\proofref}[1]{\unskip\enspace{\normalfont\small\hyperref[#1]{\mbox{(Proof, p.~\pageref*{#1}.)}}}}

\newcommand{\id}{\mathbf 1}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\eps}{\varepsilon}

\newcommand{\E}{\mathbb E}

\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}

\DeclareMathOperator{\tr}{tr}

\definecolor{ink}{HTML}{182D40}
\definecolor{sea}{HTML}{006660}
\definecolor{rust}{HTML}{9A401B}
\definecolor{slate}{HTML}{42586A}
\colorlet{leftface}{sea}
\colorlet{rightface}{rust}

\newcommand{\applink}[1]{\hyperref[#1]{\textsf{\bfseries\ref*{#1}}\,\textsf{p.\,\pageref*{#1}}}}
\newenvironment{mapindex}{\par\medskip\noindent
  \begin{minipage}{\linewidth}\small\sffamily
  \color{ink}\renewcommand{\arraystretch}{1.13}
  \begin{tabular*}{\linewidth}{@{}p{.115\linewidth}@{\extracolsep{\fill}}lp{.115\linewidth}l@{}}
  \toprule
  \multicolumn{4}{@{}l}{\textbf{Technical appendices}}\\[2pt]}
  {\bottomrule\end{tabular*}\end{minipage}}
\tikzset{
  route/.style={-{Stealth[length=2.2mm]},line width=.85pt,draw=ink!75},
  note/.style={font=\small\sffamily,align=center,text=ink},
  labeltext/.style={font=\small\sffamily\bfseries,text=ink,align=center},
  branch/.style={draw=sea!45,fill=sea!4,inner sep=5pt,align=center,
    text width=6.55cm,font=\small,text=ink},
  wide/.style={branch,text width=14.05cm},
  charge/.style={draw=rust!55,fill=rust!4}
}

\hypersetup{pdfsubject={Locality and degree in the Hamiltonian quantum PCP conjecture}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\ii}{\mathrm i}
\newcommand{\qpcp}{\mathrm{qPCP}}
\newcommand{\equivalence}{\qpcp\iff\qpcp_{(2,3)}\iff\qpcp_{(3,2)}}

\title[Locality and degree in the Hamiltonian quantum PCP conjecture]{%
  \Large\boldmath$\displaystyle\equivalence$}
\author{Leoveanu-Condrei Claudiu}
\date{}
\thanks{\copyright\ 2026 Leoveanu-Condrei Claudiu. Article and figures:
  \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}

\begin{document}
\pdfbookmark[0]{\papertitle}{title}
\begin{abstract}
For explicit rational inputs under bounded-error quantum reductions,
the Hamiltonian quantum PCP conjecture is equivalent to either of two
restrictions on qubits. The first uses rank-two projectors on the edges
of a simple bipartite graph of degree at most three. The second also
allows rank-six projectors on triples and reduces the degree bound
to two. Lowering either locality or degree without increasing the other
puts the constant-gap problem in $\mathrm P$. Our reduction starts from
unrestricted degree and preserves a constant promise gap in the mean.
Both outputs use the same cuts and finite alphabet of real rational
projectors. For fixed input locality and dimension, $m$ checks with gap
at least $\gamma$ yield $O(rm/\gamma^2)$ checks at repetition count $r$.
Every random tape preserves YES. On NO inputs, with probability at least
$1-e^{-rm}$, every state of either output has energy at least the common
NO threshold. For each fixed $t\ge1$, both formats are hard under quantum
reductions for single-proof $\mathsf{QPCP}[t]$ with adaptively chosen,
measured query indices in a fixed gate model. The gap may depend on $t$.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:question}

A star on $n$ qubits has only $n-1$ checks, yet the central qubit
occurs in every one. How can we spread its checks over many copies
without changing the answer to a constant-gap energy question?

Forcing a Bell pair into a product state can cost $1/4$ in the mean.
Moving opposite pins to separate copies can erase a cost of $1/2$
(\S\ref{sec:correlation}). We move qubits of comparable degree together,
then bound the advantage of choosing a state after the move.

How low can locality and degree go? In $\qpcp_{(k,\Delta)}$ each check
reads at most $k$ qubits and each qubit meets at most $\Delta$ checks.

\begin{center}
\phantomsection\label{drawing:dual}%
\begin{tikzpicture}[x=1cm,y=1cm,
  bit/.style={circle,fill=sea,draw=sea,minimum size=7.6pt,inner sep=0pt},
  test/.style={rectangle,draw=rust,line width=1.25pt,fill=white,
    minimum size=7pt,inner sep=0pt},
  wire/.style={draw=slate!76,line width=.85pt}]
  \foreach \x/\corners/\edges/\k/\d in {0/bit/test/2/3,7.2/test/bit/3/2}{
    \begin{scope}[xshift=\x cm]
      \node[labeltext] at (0,2.38) {Locality $\k$\quad Degree $\d$};
      \foreach \size/\name in {1.86/o,.81/i}{
        \foreach \n/\u/\v in {1/-1/1,2/1/1,3/1/-1,4/-1/-1}{
          \coordinate (\name\n) at (\u*\size,\v*\size);
        }
      }
      \foreach \a/\b in {1/2,2/3,3/4,4/1}{
        \foreach \p/\q in {o\a/o\b,i\a/i\b,o\a/i\a}{
          \draw[wire] (\p) -- (\q) node[midway,\edges] {};
        }
      }
      \foreach \n in {1,...,4}{
        \node[\corners] at (i\n) {};
        \node[\corners] at (o\n) {};
      }
    \end{scope}
  }
  \node[labeltext] at (3.6,1.52) {incidences only};
  \node[bit] at (3.6,.68) {};
  \node[note,sea] at (3.6,.28) {qubit};
  \node[test] at (3.6,-.28) {};
  \node[note,rust] at (3.6,-.68) {check};
\end{tikzpicture}
\captionof{figure}{Three checks share a qubit on the left. On the right
each check reads three qubits. The cube illustrates incidences only:
we do not require planarity, and the second format also uses pairs.}
\label{fig:dual}
\end{center}

At a vertex of degree three we arrange for two pair checks to commute.
One triple can then reject if either rejects
(\hyperref[drawing:merge]{Figure~\ref*{fig:grouping}}).
The merge saves one check, so we must recalibrate the mean.

\clearpage
\section{Main results}\label{sec:result}

Fix integers $q\ge1$, $d\ge2$ and a rational $0<\gamma\le1$.
An input lists $m\ge1$ positive contractions with entries in
$\Q+\ii\Q$. Each acts on an ordered tuple of at most $q$ distinct
sites of dimensions at most $d$. After extending each check by identity,
we write the mean and its ground energy as
\[
  H=\frac1m\sum_{j=1}^m h_j,\qquad e(H)=\lambda_{\min}(H).
\]
The problem distinguishes YES, $e(H)\le a$, from NO, $e(H)\ge b$, for supplied
rational cuts $0\le a<b\le1$ with $b-a\ge\gamma$. Degree counts
occurrences at a site. Terms may repeat, need not commute and may be
scalars on the empty support. There is no input degree bound.

Each site fits in $\ell=\ceil{\log_2 d}$ qubits. We use $k=\max\{2,q\ell\}$
to bound the resulting locality. On the sampling branch each check gets
$T$ slots per register. The routing step in \S\ref{sec:ports} uses at most
$L$ qubits per intermediate check on average. We set
\[
  T=\ceil{\frac{512(1+7k/10)}{25\gamma^2}},\qquad
  L=\begin{cases}2493&k=2,\\160k8^k&k>2.\end{cases}
\]
Of these two quantities, only $T$ depends on the gap floor.

\begin{theorem}[Two qubit normal forms]\label{thm:normal}
There are rational cuts $0<A<B<1$ and a finite alphabet of real rational
orthogonal projectors depending only on $q,d,\gamma$. For each integer
$r\ge1$ a randomized classical algorithm prints either requested row of
Table~\ref{tab:outputs} with these cuts and this alphabet on every random tape.
The printed mean $K$ satisfies
\[
 \begin{aligned}
 e(H)\le a&\implies e(K)\le A \quad\text{on every tape},\\
 e(H)\ge b&\implies \Pr[K\succeq B\id]\ge 1-\exp(-rm).
 \end{aligned}
\]
The output has at most $89LrTm$ qubits and $72LrTm$ checks.
At most $rTqm\ceil{\log_2 m}$ independent fair bits suffice.

For fixed $q,d$, the algorithm is uniform in $r,\gamma$ and runs
in time polynomial in the input length, $r$, $\ceil{1/\gamma}$ and
the bit length of $\gamma$. For some constant $C_{q,d}$, the gap $B-A$
is at least $2^{-C_{q,d}\ceil{1/\gamma}}$ and every alphabet entry takes
at most $C_{q,d}\ceil{1/\gamma}$ bits for its real part.\proofref{app:assembly}
\end{theorem}

\begin{center}
\captionof{table}{The projector alphabet and the cuts are common to both rows.}
\label{tab:outputs}\par\medskip
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}lclY@{}}
\toprule
Locality, degree & Local ranks & Supports & Geometry\\
\midrule
$(2,3)$ & $2$ & Pairs & Simple bipartite graph\\
$(3,2)$ & $2,6$ & Pairs, triples & Distinct slots share at most one qubit\\
\bottomrule
\end{tabularx}
\end{center}

\smallskip\noindent\textbf{One draw suffices for both formats.}
Write $K_0(u),K_1(u)$ for the two means printed from the same random
bits $u$. On a NO input we have the stronger conclusion
\[
 \Pr_u\bigl[K_0(u)\succeq B\id\ \text{and}\ K_1(u)\succeq B\id\bigr]
 \ge 1-e^{-rm}.
\]
Both printers use the same intermediate list (\S\ref{sec:bands}).
If it satisfies its lower bound, both outputs do too. We may choose
which list to use, and which state to test, after seeing the draw.
On YES inputs the two low-energy witnesses need not be the same.

\smallskip\noindent\textbf{How small is the gap?}
For fixed input parameters the lower bound in Theorem~\ref{thm:normal}
is independent of $m$, but the cuts we construct satisfy
$B-A<10^{-7833}$ (\S\ref{sec:open}). This is a cost of our choice of
parameters. Since $A>0$, a YES instance may be frustrated.

\clearpage

\begin{theorem}[Coordinatewise minimality]\label{thm:easy}
For fixed $q,d,\gamma$, one deterministic polynomial-time algorithm
decides the promise problem if locality is at most one, degree is at
most one, or locality and degree are both at most two.\proofref{app:easy}
\end{theorem}

\begin{center}
\begin{tikzpicture}[x=1.18cm,y=.96cm,
  endpoint/.style={draw=rust,line width=1.1pt,fill=white,circle,inner sep=3pt}]
  \fill[sea!10] (.55,.55) -- (3.7,.55) -- (3.7,1.45) --
    (2.45,1.45) -- (2.45,2.45) -- (1.45,2.45) -- (1.45,3.7) -- (.55,3.7) -- cycle;
  \draw[route] (.45,.4) -- (4,.4) node[below,note]{locality};
  \draw[route] (.45,.4) -- (.45,4.05) node[above,note]{degree};
  \foreach \i in {1,2,3}{
    \node[below] at (\i,.4) {$\i$};
    \node[left] at (.45,\i) {$\i$};
  }
  \foreach \x/\y in {1/1,1/2,1/3,2/1,2/2,3/1}
    \fill[sea] (\x,\y) circle (2.5pt);
  \node[endpoint] (left) at (2,3) {};
  \node[endpoint] (right) at (3,2) {};
  \node[note,rust] (both) at (3.68,3.51) {equivalent\\to $\qpcp$};
  \draw[rust,thin] (both.west) -- (left) (both.south) -- (right);
  \node[above,note,rust,inner sep=1pt] at (1.93,3.22) {$(2,3)$};
  \node[right,note,rust] at (3.14,2) {$(3,2)$};
  \node[labeltext,sea,inner sep=0pt] at (1.52,1.53) {in $\mathrm P$};
  \begin{scope}[xshift=6.9cm,x=.54cm]
    \node[labeltext] at (5.5,3.45) {A path at $(2,2)$};
    \foreach \a/\b in {0/3,4/7,8/11}{
      \fill[sea!9,rounded corners=3pt] (\a-.42,1.1) rectangle (\b+.42,1.93);
      \draw[sea,very thick] (\a,1.52) -- (\b,1.52);
      \draw[sea,very thick] (\a,2.64) -- (\b,2.64);
    }
    \foreach \x in {3,7}{
      \draw[ink,dash pattern=on 2pt off 1.5pt,line width=1.1pt] (\x,2.64) -- ++(1,0);
      \draw[rust!65!black,line width=1.8pt,line cap=round]
        (\x+.31,2.39) -- ++(.38,.5);
    }
    \foreach \x in {0,...,11}{
      \foreach \y in {1.52,2.64}
        \fill[ink] (\x,\y) circle (2.1pt);
    }
    \node[note,sea] at (5.5,.67) {Three independent blocks};
  \end{scope}
\end{tikzpicture}
\captionof{figure}{The shaded region extends along the row and column
at one. At $(2,2)$ the cuts leave bounded pieces. At either open point
the incidence graph can branch.}
\label{fig:coordinates}
\end{center}

Lowering either coordinate of $(2,3)$ or $(3,2)$ without increasing
the other gives one of the easy regimes.

The gap convention matters even on a line. Gharibian, Karaiskos and
Rudolph prove QMA-completeness for a qubit chain with an inverse-polynomial
sum gap \cite[Definition~1 and Theorem~1]{gkr}. After absorbing the
fields into adjacent bonds, let $J>0$ bound the norms of the $n-1$
bonds $K_i$. Replacing each by $(\id+K_i/J)/2$ converts a sum gap
$\delta$ to $\delta/[2J(n-1)]$ in the mean.

\subsection{The hardness convention}
Write $\qpcp$ for QMA-hardness of the problem above for some fixed
$q,d,\gamma$, and $\qpcp_{(k,\Delta)}$ for its restriction to qubits
with locality at most $k$ and degree at most $\Delta$. A many-one reduction is
a uniform polynomial-time quantum algorithm producing a classical
instance in the correct case with probability at least $1/2+\eps$
for some fixed $\eps>0$ on every promised input.

\begin{corollary}[Hamiltonian quantum PCP]\label{cor:equivalence}
Under this bounded-error convention,
\[
                  \equivalence .
\]
Each restriction remains equivalent to $\qpcp$ with the geometry and
ranks in Table~\ref{tab:outputs}, fixed cuts and a fixed finite alphabet.
The same cuts work for both restrictions.\proofref{app:equivalence}
\end{corollary}

Thus, assuming $\qpcp$, a BQP algorithm for either endpoint at the
\emph{delivered} gap $B-A$ would give $\mathsf{QMA}=\mathsf{BQP}$
(Appendix~\ref{app:equivalence}).

Independently of $\qpcp$, we consider verifiers that make at most $t$
adaptive queries to one proof. They measure the query indices and have
completeness $2/3$ and soundness $1/3$ \cite[\S3, Definitions~4--5]{bhw}.
Both verifier and reduction use $H,S,T,X$, CNOT and Toffoli.

\begin{corollary}[Fixed-query verifiers]\label{cor:queries}
For each fixed integer $t\ge1$ there are rational cuts $0<A_t<B_t<1$ and a
finite real rational projector alphabet, common to both rows of
Table~\ref{tab:outputs}, for which each problem is hard for single-proof
$\mathsf{QPCP}[t]$ under quantum polynomial-time many-one reductions
with success at least $2/3$.\proofref{app:queries}
\end{corollary}

In this model the pair row answers the fixed-$t$ version of
Weggemans's Open Problem~6.5.1 \cite[p.~165]{weg}. The gap may depend
on $t$ \cite[cf.\ Corollary~3]{bhw}. Section~\ref{sec:query-implementation}
gives a sufficient accuracy bound for another gate set.

\clearpage
\section{Technical overview: reducing degree first}\label{sec:overview}
\pdfbookmark[2]{Two reductions with a common first step}{proofmap}
\noindent{\small\sffamily\bfseries\color{sea}PROOF MAP\hfill\romanid\enspace/\enspace\MakeUppercase{\topic}}\par
\smallskip
\noindent\makebox[\linewidth]{%
\begin{tikzpicture}[x=1cm,y=-1cm,
  gap/.style={text=rust,font=\boldmath,inner sep=0pt},
  gap arrow/.style={route,draw=rust,line width=1.2pt}]
\node[labeltext] at (2.35,-.91) {After relocation};
\node[labeltext] at (7.4,-.91) {Weighted pairs};
\node[labeltext] at (12.45,-.91) {Printed projectors};
\node[gap] (first) at (2.35,-.43) {$b_1-a_1\ge 28\eta$};
\node[gap] (second) at (7.4,-.43) {$b_2-a_2\ge g$};
\node[gap] (last) at (12.45,-.43) {$B-A=z^2g/12$};
\draw[gap arrow,shorten <=9pt,shorten >=9pt] (first.east) -- (second.west);
\draw[gap arrow,shorten <=9pt,shorten >=9pt] (second.east) -- (last.west);
\node[wide,minimum height=1.48cm] (band) at (7.4,.8)
  {\textsf{Fixed-query verifier (Appendix~\ref{app:queries}, Corollary~\ref{cor:queries})}
   \enspace{\color{sea}\boldmath$\longrightarrow$}\enspace
   \textsf{\textbf{Unrestricted-degree list}\quad\S\ref{sec:bands}}\\[4pt]
   $H=m^{-1}\sum_j h_j$, $b-a\ge\gamma$.\quad
   Direct: $m_1=m$.\quad Aligned sampling and repair: $m_1=rTm$.};
\node[branch,minimum height=2.06cm] (yes) at (3.68,3.10)
  {\textsf{\textbf{Completeness}\quad\S\ref{sec:complete}}\\[3pt]
   One trial state per band.\\
   On every tape, with $\eta=\gamma/64$,\\[2pt]
   $e(H)\le a\Rightarrow e(H_1)\le a+25\eta$.};
\node[branch,charge,minimum height=2.06cm] (no) at (11.12,3.10)
  {\textsf{\textbf{Soundness}\quad\S\ref{sec:soundness}}\\[3pt]
   Joint operator and repair bound.\\
   With probability at least $1-e^{-rm}$,\\[2pt]
   $e(H)\ge b\Rightarrow H_1\succeq(b-11\eta)\id$.};
\node[labeltext,sea,inner sep=0pt] at (7.4,1.81) {Two estimates for the same list};
\draw[route] (band.south -| yes) -- (yes);
\draw[route] (band.south -| no) -- (no);
\node[wide,minimum height=1.78cm] (pairs) at (7.4,5.63)
  {\textsf{\textbf{Bounded degree to weighted pairs}\quad\S\S\ref{sec:ports}--\ref{sec:triple}}\\[3pt]
   We select usable ports on each chain and bound the cost of leaving the path subspace.\\
   The mean over $M$ edges of a simple bipartite graph has gap at least
   {\color{rust}\boldmath$g=3\gamma/(128LB_0)$}.};
\draw[route] (yes.south) -- (pairs.north -| yes);
\draw[route] (no.south) -- (pairs.north -| no);
\node[wide,minimum height=1.42cm] (path) at (7.4,7.79)
  {\textsf{\textbf{Projector paths}\quad\S\ref{sec:paths}}\quad
   $i\mathbin{-}p\mathbin{-}q\mathbin{-}j$\\[3pt]
   Each of the $M$ weighted edges and $2M$ calibration edges gives one path.};
\draw[route] (pairs.south) -- (path.north);
\node[branch,minimum height=1.94cm] (two) at (3.68,10.05)
  {\textsf{\textbf{Keep both end checks}}\qquad $(2,3)$\\[4pt]
   Rank-two pairs only.\\[2pt]
   $D=9M$ checks.};
\node[branch,minimum height=1.94cm] (three) at (11.12,10.05)
  {\textsf{\textbf{Merge at cubic vertices}}\qquad $(3,2)$\\[4pt]
   $h_{\rm grp}$ rank-six triples; the rest are pairs.\\[2pt]
   $D=9M-h_{\rm grp}$ checks.};
\node[labeltext,sea,inner sep=0pt] at (7.4,8.79) {Choose one format};
\draw[route] (path.south -| two) -- (two);
\draw[route] (path.south -| three) -- (three);
\node[wide,charge,minimum height=1.72cm] (cuts) at (7.4,12.46)
  {\textsf{\textbf{Calibrate with the actual count}\quad\S\ref{sec:calibration}\quad Theorem~\ref{thm:normal}}\\[3pt]
   Proposition~\ref{prop:projectors}:\quad
   $\abs{\lambda_{\min}(H(z))-z^2\lambda_{\min}(\mathcal W)}\le3CMz^4$ for the sum.\\
   The calibration weights depend on $D$. Both means have gap {\color{rust}\boldmath$B-A=z^2g/12$}.};
\draw[route] (two.south) -- (cuts.north -| two);
\draw[route] (three.south) -- (cuts.north -| three);
\node[wide,minimum height=1.3cm] (end) at (7.4,14.58)
  {\textsf{\textbf{Compose with a bounded-error reduction}\quad Corollary~\ref{cor:equivalence}}\\[4pt]
   $\equivalence$};
\draw[route] (cuts.south) -- (end.north);
\end{tikzpicture}}
\begingroup\captionof{figure}{The gap bounds apply to the means.
The verifier construction supplies one possible input list. From there,
only relocation uses random bits. Forgetting the restrictions gives the
reverse implications. Theorem~\ref{thm:easy} uses a separate partition
into bounded pieces (Figure~\ref{fig:coordinates}).}
\label{fig:map}\par\endgroup
\begin{mapindex}
\applink{app:relocation}& Aligned relocation &\applink{app:assembly}& Theorem~\ref{thm:normal} and bit cost\\
\applink{app:weighted}& Weighted interactions &\applink{app:equivalence}& Composition of reductions\\
\applink{app:projectors}& Projector error &\applink{app:queries}& Fixed-query verifiers\\
\applink{app:easy}& The smaller pairs &\applink{proof:calibration}& Calibration of the mean\\
\end{mapindex}
\clearpage

\subsection{The cost of cutting a chain}\label{sec:cuts}

When locality and degree are both at most two, the pair checks form
paths and cycles. Parallel edges exhaust both endpoint degrees.
Cutting every $s$th bond of a path leaves blocks of at most $s$ sites;
a cycle needs at most one extra cut. With the original denominator $m$,
each deletion costs at most $1/m$. Thus $s$ need depend only on the gap.

For planar pairs of bounded degree, the Klein--Plotkin--Rao
decomposition used by Bansal, Bravyi and Terhal \cite[\S3.1]{bbt}
leaves bounded components after deleting at most $\eps m$ edges of
unit weight, for any fixed $\eps>0$. With $\eps<\gamma/4$ we can
estimate each component minimum within $\gamma/4$ per retained term.
The sum divided by the original $m$ then has error below $\gamma/2$.
Thus the planar cube in
\hyperref[drawing:dual]{Figure~\ref*{fig:dual}} illustrates a tractable
special case of the pair format.

At locality one all terms at a site can be summed there. At degree
one the nonempty supports are disjoint. Neither case needs any cuts.
Appendix~\ref{app:easy} gives a single algorithm for all three regimes.

\subsection{Two ways to lose the promise}\label{sec:correlation}

\emph{The cost of separating qubits.} The Bell state
$(\ket{00}+\ket{11})/\sqrt2$ passes both checks
\[
             \frac{\id-XX}{2},\qquad \frac{\id-ZZ}{2}.
\]
A product state with Bloch coordinates $x_i,z_i$ has mean energy
$(2-x_1x_2-z_1z_2)/4\ge1/4$. Repeating both checks equally often
makes both degrees arbitrarily large. Our upper bound keeps equal-degree
qubits in the same band. A check reads them in the same copy, so the
Bell pair can stay intact (\S\ref{sec:complete}).

\emph{The benefit of separating checks.} On one qubit the opposite
pins $\ket0\bra0$ and $\ket1\bra1$ have mean $\id/2$. Assigning them
to different copies drops the minimum to zero, even with equal loads.

\begin{center}
\phantomsection\label{drawing:pins}%
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,
  wire/.style={line width=.8pt,ink!75},
  site/.style={circle,draw=ink,fill=white,inner sep=3pt},
  pin/.style={draw,rounded corners=2pt,inner sep=4pt,minimum width=1.1cm}]
  \node[pin,sea] (p) at (0,.66) {$\ket{0}\bra{0}$};
  \node[pin,rust] (q) at (0,-.66) {$\ket{1}\bra{1}$};
  \node[site] (v) at (1.78,0) {$i$};
  \draw[wire] (p) -- (v) -- (q);
  \node[labeltext] at (.9,-1.45) {One site};
  \draw[route] (2.30,0) -- (4.67,0)
    node[midway,above=2pt,labeltext] {$1/2\to 0$}
    node[midway,below=2pt,note] {before rounding};
  \node[pin,sea] (pp) at (5.91,.66) {$\ket{0}\bra{0}$};
  \node[pin,rust] (qq) at (5.91,-.66) {$\ket{1}\bra{1}$};
  \node[site] (a) at (7.95,.66) {$i_1$};
  \node[site] (b) at (7.95,-.66) {$i_2$};
  \draw[wire] (pp) -- (a) (qq) -- (b);
  \node[right=5pt of a,ink] {$\ket{1}$};
  \node[right=5pt of b,ink] {$\ket{0}$};
  \node[labeltext] at (7.07,-1.45) {Equal loads on two copies};
\end{tikzpicture}
\captionof{figure}{Each copy on the right satisfies its own pin.
Section~\ref{sec:loads} gives a balanced placement with this pattern
and shows why repair leaves it unchanged.}
\label{fig:pins}
\end{center}

Our lower bound compares the sampled operator with the result of reading
the entire list on one copy of each band. Before repair the per-check
address laws agree. We bound both the operator deviation and the cost
of repair (\S\ref{sec:soundness}).

\subsection{Why the product across bands is affordable}

In the general case we measure a random subset of whole site blocks in
random Pauli bases. Revealing one more block can change the conditional
state of an unmeasured target. The expected squared change in
Hilbert--Schmidt norm equals the expected gain in purity. We sum these
gains for one target and integrate over a common sampling parameter.
The result is a difference of expected purities, at most one.

A neighbor of much lower degree shares only a small fraction of the
target's checks. Weighting the changes by those fractions bounds the
cost of dropping correlations across well-separated bands. A shift
of the band boundaries limits the exceptional checks. For qubit pairs
we use weak measurements to disturb the state less while retaining the
same purity bound (\S\ref{proof:bands}).

\clearpage
\subsection{Comparison with earlier work}\label{sec:comparison}

\par\smallskip\noindent\textit{Maximum degree versus list length.}
Brand\~ao and Harrow state the two-local qubit equivalence
\cite[\S1.1, after Conjecture~2]{bh}. The simulation they cite assumes
bounded occurrences per input qubit \cite[p.~2]{bdlt}. Buhrman, Helsen
and Weggemans identify this restriction and give a sparsification to
linearly many terms \cite[\S\S1.4 and 5.1]{bhw}. As the star in the
introduction illustrates, a linear bound on the number of terms does
not bound the maximum degree. Basu et al.\ also distinguish dilution
from degree reduction \cite[\S1.3]{basu}.

Proposition~\ref{prop:relocation} bounds the number of occurrences at
\emph{every} site, on every tape. Its input need not be sparse. Only
after this step do we replace the bounded-degree list by weighted pairs
and then unweighted projectors. At each step we normalize by the number
of terms actually printed, including penalties and calibration checks.

\smallskip\noindent\textit{What must be preserved?}
Oliveira and Terhal reduce Pauli degree on spatially sparse inputs
\cite[Figs.~4--5 and Lemma~2]{ot}. Harley et al.~bound the additive
ground-energy error of parallel gadgets at bounded degree
\cite[Theorem~25]{harley}. We route each pair occurrence separately
and realize the final interactions by unweighted projectors.

Aharonov and Zhou's obstruction \cite[Appendix~J, Definition~14 and
Theorem~6]{az} concerns localized encodings with sufficiently small
incoherence on the low-energy subspace and a lower bound on the
energy expectation of encoded high-energy eigenstates. Our reduction
preserves the two promise cases. A YES witness can depend on the
tape. On NO inputs the same successful tape must work against
\emph{all} states.

\smallskip\noindent\textit{Which gap and which alphabet?}
The number of allowed interactions and their projectivity are separate
restrictions. Hecker's constant-gap reduction uses one fixed effect,
which need not be a projector. We allow a finite set but require
projectors. Table~\ref{tab:prior} compares the gaps after normalization.

\begin{center}
\captionof{table}{Promise gaps per check. For the two inverse-polynomial
results, $\delta$ is the promised gap of the cited sum and $m$ its
number of terms. The two constant-gap rows start from a constant
gap in the mean.}
\label{tab:prior}\par\medskip
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabularx}{\linewidth}{@{}lYl@{}}
\toprule
Result & Output & Gap in the mean\\
\midrule
Hecker \cite[Cor.~75]{sih} & One fixed effect of arity $3k+3$, assuming hardness at qubit locality $k$ & Constant\\
Hecker \cite[Thm.~8, Cor.~9]{two} & Fixed rank-three pair projector on a simple directed graph & $\delta/m$ (Cor.~9)\\
Gharibian et al.~\cite[Thm.~1]{qmc} & Unit-weight Quantum Max Cut on an induced triangular-lattice graph of degree at most three & $\delta/(4m)$\\
Theorem~\ref{thm:normal} & Either row of Table~\ref{tab:outputs}, from arbitrary degree & Constant\\
\bottomrule
\end{tabularx}
\end{center}

For Quantum Max Cut we use the loss $(3\cdot\id+XX+YY+ZZ)/4$ per edge,
with $\delta$ in the units of \cite[Problem~1]{qmc}. Our alphabet can
depend on the input locality, dimension and gap floor. Once chosen,
it works for both rows of Table~\ref{tab:outputs}, for all list lengths
and all repetition counts.

\clearpage
\section{Construction of the two normal forms}\label{sec:construction}

\subsection{One address per band}\label{sec:bands}

In the Bell example of \S\ref{sec:correlation}, a check must read both
halves from the same copy to see their correlation. We group sites of
comparable degree into bands. Within a slot, all sites in the same
band use one copy index. Equal-degree sites therefore stay together,
while a lower-degree band can use fewer copies.

\begin{center}
\begin{tikzpicture}[x=1.0cm,y=.61cm,font=\small,
  bit/.style={draw=ink!55,circle,fill=white,inner sep=1.8pt},
  hit/.style={bit,fill=sea,draw=sea}]
  \node[labeltext] at (1.5,4.56) {Higher degree};
  \node[labeltext] at (6,4.56) {Lower degree};
  \node[note,anchor=east] at (-.93,3.74) {blocks};
  \node[note,anchor=east] at (-1.2,1.5) {copy index};
  \draw[slate,->] (-.88,3.74) -- (-.32,3.74);
  \draw[slate,->] (-1.08,2.95) -- (-1.08,.05);
  \foreach \x/\y/\width in {0/2/3,5/3/2}
    \draw[sea!55,fill=sea!9,rounded corners=3pt,line width=1.1pt]
      (\x-.33,\y-.36) rectangle (\x+\width+.33,\y+.36);
  \foreach \x/\lab in {0/i,1/j,2/{},3/{},5/{},6/k,7/{}}{
    \node[ink] at (\x,3.74) {$\lab$};
  }
  \foreach \y/\rowindex in {3/0,2/1,1/2,0/3}{
    \draw[ink!20,rounded corners=3pt] (-.33,\y-.36) rectangle (3.33,\y+.36);
    \node[left,ink] at (-.44,\y) {\rowindex};
    \foreach \x in {0,1,2,3} \node[bit] at (\x,\y) {};
  }
  \foreach \y/\rowindex in {3/0,2/1}{
    \draw[ink!20,rounded corners=3pt] (4.67,\y-.36) rectangle (7.33,\y+.36);
    \node[right,ink] at (7.44,\y) {\rowindex};
    \foreach \x in {5,6,7} \node[bit] at (\x,\y) {};
  }
  \draw[sea,very thick] (0,2) -- (1,2) -- (1.45,2.5)
    -- (5.55,2.5) -- (6,3);
  \foreach \x/\y in {0/2,1/2,6/3} \node[hit] at (\x,\y) {};
  \node[note,rust] at (6,.55) {one draw\\per touched band};
\end{tikzpicture}
\captionof{figure}{A slot reads $i,j$ in the higher-degree band and $k$
in the lower-degree band. One draw selects copy~1 for both $i$ and
$j$. An independent draw selects copy~0 for $k$. Repair can change
the rows but cannot separate $i$ and $j$.}
\label{fig:alignment}
\end{center}

If $q=1$, we first replace the $c$ terms at each active site by $c$
copies of their average on separate sites. This gives degree at most
one. For all $q$ we encode each active site in a block of $\ell$ qubits,
give each scalar one private qubit and round the effects.

\emph{The schedule.} We allow $\eta=\gamma/64$ for rounding. A block has
dimension at most $d_{\rm blk}=2^\ell$. For $q\ge2$ we set
$H_*=2\ceil{\log_2(2q\,d_{\rm blk}\,3^{4\ell-2})}$.

In this case the bands have base $b_*$ and width $W$ given by
\[
 (b_*,W)=
 \begin{cases}
 ((129/128)^3,\ceil{77/(24\eta)}) & q=d=2,\\
 (2,\ceil{[2H_*(q-1)+(38-18/d_{\rm blk})q]/(24\eta)}) &\text{otherwise}.
 \end{cases}
\]
The ratio of degrees in one band is at most $R=\ceil{b_*^W}$. The
degree cap is $\Delta=\ceil{\max(q,12/5)RT}$ for $q\ge2$ and $\Delta=1$
for $q=1$. We use the direct branch if $q=1$ or every original degree
is at most $\Delta$.

Otherwise block $i$ of degree $d_i$ lies in band
$\floor{(\floor{\log_{b_*} d_i}+s)/W}$. We choose the first shift
$0\le s<W$ minimizing the correlation cost bound of
\S\ref{proof:bands}. A band $B$ of peak degree $M_B$ gets
$s_B=\ceil{M_B/R}$ copies in each of $r$ disjoint registers.
Each occurrence gets $T$ slots per register. We draw the addresses
in Figure~\ref{fig:alignment} afresh for each slot. A second pass
places any slots that would have exceeded the cap.

Finally we drop idle qubits and attach a sign qubit to each remaining
qubit. A check uses its rounded matrix for uniformly positive $Y$ signs,
its conjugate for uniformly negative signs and the identity otherwise.
The resulting list has $n_1$ qubits, $m_1$ checks and mean $H_1$.

\begin{proposition}[Aligned relocation]\label{prop:relocation}
On every tape the real rational list has arity at most $2k$,
degree at most $\Delta$ and a fixed finite alphabet for $q,d,\gamma$.
In the direct case $m_1=m$ and no coins are used; otherwise $m_1=rTm$.
In both cases
\[
 m_1/\Delta\le n_1\le 2krm,\qquad n_1\le 2km_1 .
\]
With $a_1=a+25\eta$ and $b_1=b-11\eta$, the gap is at least $28\eta$.
YES implies $e(H_1)\le a_1$ on every tape; NO implies
$\Pr[H_1\succeq b_1\id]\ge1-e^{-rm}$.
\proofref{app:relocation}
\end{proposition}

\clearpage
\subsection{One port per incidence}\label{sec:ports}

A simple graph has no parallel edges. To keep repeated pair interactions,
we give each occurrence its own place on a chain. First we
expand the real checks in Pauli words and discard zero coefficients
before assigning mediators. We remove $Y$ letters in pairs, shorten
long words and replace triples and mixed pairs. This leaves $XX$ and
$ZZ$ pairs, one-site fields and scalars.

\begin{center}
\begin{tikzpicture}[x=1.48cm,y=.95cm,
  port/.style={draw=ink,line width=.9pt,fill=white,circle,inner sep=3pt},
  data/.style={port,fill=ink}]
  \draw[ink,thick] (0,2)--(5,2) (0,0)--(5,0);
  \node[data,label=left:$i$] at (0,2) {};
  \node[data,label=right:$j$] at (5,0) {};
  \foreach \p in {0,2,4}{
    \node[port,label=above:$\p$] at (1+\p,2) {};
    \node[port,label=below:$\p$] at (4-\p,0) {};
  }
  \foreach \p in {1,3}{
    \node[data,label=above:$\p$] at (1+\p,2) {};
    \node[data,label=below:$\p$] at (4-\p,0) {};
  }
  \draw[route,sea,line width=1.2pt] (3,1.86) -- (3,.15)
    node[midway,right=5pt,note,sea] {from $i$: $2\to1$};
  \draw[route,rust,line width=1.2pt] (2,.14) -- (2,1.85)
    node[midway,left=5pt,note,rust] {from $j$: $2\to1$};
\end{tikzpicture}
\captionof{figure}{Two parallel occurrences are oriented oppositely.
Each bridge leaves an even port and arrives at an odd port, never
using position zero. The arrows assign ports, not directed interactions.
Filled and open circles give the bipartition.}
\label{fig:ports}
\end{center}

For each site and axis with $s\ge1$ pair incidences we add a chain of
$2s+1$ spins. On ordered strings with one wall, a flip within this
subspace moves the wall one step. We test how the other positions
respond to a drive at position zero. At most one response is too small
to use. Balancing the orientations leaves enough ports of each parity for a bipartite
graph. A penalty limits the advantage of leaving the one-wall subspace.

The comparison starts with the sum $G=m_1H_1$ in the signed table form
of Proposition~\ref{prop:relocation}. We need only $n_1\le2km_1$ and
$m_1\le n_1\Delta$ for the counts, and $b_1-a_1\ge7\delta$ for the cuts,
where $\delta=\gamma/16$. Let $\ell_0$ count the qubits after routing,
before we separate the axes (\S\ref{sec:triple}).

Each edge $e=ij$ of the output graph carries a Pauli product
$R_e\in\{X_iX_j,Z_iZ_j\}$ with dyadic weight $w_e$. Let $M$ be the
number of edges. The dyadic shift $c$ and the weights can depend on
the list. One power of two $B_0$ works for the family. The signed sum
and the mean are
\[
 J'=c\id+\sum_e w_e R_e,\qquad
 K_{\rm w}=\frac1M\sum_e\frac{\id+(w_e/B_0)R_e}{2}.
\]
Only the sum carries the shift. We account for it in the cuts of the mean.

\begin{proposition}[Reduction to weighted $XX$ and $ZZ$ edges]
\label{prop:weighted}
A deterministic algorithm constructs a simple bipartite graph of degree
at most three on $9\ell_0$ qubits. Its weights satisfy
$0<\abs{w_e}\le B_0/2$. The counts obey
\[
 n_1\le\ell_0\le Lm_1,\qquad 4\ell_0\le M\le8\ell_0 .
\]
The sum error is
$\abs{\lambda_{\min}(J')-\lambda_{\min}(G)}\le\delta m_1/2$.
The mean $K_{\rm w}$ preserves both promise cases with the cuts
\[
 \begin{aligned}
 a_2&=\frac12+\frac{m_1(a_1+\delta/2)-c}{2MB_0},&
 b_2&=\frac12+\frac{m_1(b_1-\delta/2)-c}{2MB_0},\\
 \frac38&\le a_2<b_2\le\frac58,&
 b_2-a_2&\ge g:=\frac{3\gamma}{128LB_0}.
 \end{aligned}
\]
The ratios $w_e/B_0$ lie on a grid of spacing $1/(128s_0)\le g/24$.
The integers $B_0,s_0\ge1$ are common to the family and, at fixed $k$,
polynomially bounded in $\Delta,\ceil{1/\gamma}$.\proofref{app:weighted}
\end{proposition}

\clearpage
\subsection{Two letters, three sites}\label{sec:triple}

After routing, one qubit can still meet two interactions on each axis.
We split it into a triple $(a,c,b)$ with penalty
\[
                 T_{\rm tr}(\sqrt2\,\id-Z_aZ_c-X_cX_b).
\]
The $X$ interactions go to $a$ and the $Z$ interactions to $b$. Each
outside site now meets at most two routed terms and one internal bond.
On the ground space each port attenuates its letter by $1/\sqrt2$.
We therefore double the pair coefficients and multiply the fields by $\sqrt2$.

The first sign qubits made the input matrices real. A second set removes
fields. At every physical site $v$ of every triple we introduce sign qubits
$s(v,X)$ and $s(v,Z)$, even for absent fields. A field $fR_v$ becomes
$fR_vR_{s(v,R)}$. A mirror of each pair penalizes disagreements of the
two corresponding signs. The normalized graph now has one effect
$(\id+uR_iR_j)/2$ on each edge $ij$, with $R=X$ or $Z$ and $0<\abs u\le1/2$.

\subsection{From weighted pairs to projectors}\label{sec:paths}

We replace an edge $ij$ by a path $i,p,q,j$. The middle projector rejects
the singlet and $\ket{11}$. In the computational basis of the private
qubit, the end projector with tilt $t$ at site $v$ is
\[
    \frac{1}{1+t^2}
    \begin{pmatrix} t^2\id & t R_v\\ t R_v & \id\end{pmatrix},
    \qquad (v,t)=(i,z)\ \text{or}\ (j,-uz).
\]
The interaction through the private pair appears at order $z^2$.

\begin{center}
\phantomsection\label{drawing:merge}\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  old/.style={draw=ink,fill=ink,rectangle,inner sep=2.2pt},
  port/.style={draw=ink,fill=white,circle,inner sep=2pt}]
  \foreach \x in {0,7.7}{
    \begin{scope}[xshift=\x cm]
      \ifdim\x pt>1pt
        \draw[sea,thick,fill=sea!12,rounded corners=3pt]
          (-.3,0) -- (1.22,1.1) -- (1.22,-.25) -- (-.15,-.25) -- cycle;
        \node[sea] (merge) at (.25,1.36) {$P+Q-PQ$};
        \draw[sea,thin] (merge.south) -- (.67,.44);
      \else
        \draw[sea,very thick] (0,0) -- (1,.78) (0,0) -- (1,0);
        \node[sea] at (.32,.65) {$P$};
        \node[sea] at (.86,-.29) {$Q$};
      \fi
      \draw[rust,very thick] (0,0) -- (1,-.78);
      \foreach \y/\a in {.78/X,0/X,-.78/Z}{
        \draw[ink,dashed,thick] (1,\y) -- (2.1,1.4*\y);
        \draw[ink,thick] (2.1,1.4*\y) -- (3.2,1.4*\y);
        \node[port] at (1,\y) {};
        \node[port] at (2.1,1.4*\y) {};
        \node[old] at (3.2,1.4*\y) {};
        \node[right,ink] at (3.35,1.4*\y) {$\a$};
      }
      \node[old] at (0,0) {};
    \end{scope}
  }
  \draw[route] (4.38,0) -- (6.76,0)
    node[midway,above=2pt,note] {9 slots $\to$ 8}
    node[midway,below=3pt,note] {\hyperref[sec:denominator]{Total: $9M-h_{\rm grp}$}};
  \node[labeltext] at (1.55,-1.62) {Three checks at the center};
  \node[labeltext] at (9.25,-1.62) {Two checks at the center};
\end{tikzpicture}
\captionof{figure}{Two $X$ leaves at one vertex become one rank-six
check on the shaded triple. Squares are old qubits, open
circles private ones. All middle bonds (dashed) stay in place. Each
private qubit still belongs to two checks. Each merge saves one
slot in $9M-h_{\rm grp}$ (\S\ref{sec:denominator}).}
\label{fig:grouping}
\end{center}

At a cubic vertex at least two leaves use the same axis. They commute:
in each eigenspace of that Pauli operator they act on separate private qubits.
In the second format we replace two such leaves $P,Q$ by $P+Q-PQ$.
At zero tilt the subtraction $-PQ$ acts only when both private bits
are excited. At fixed edge weights the two formats have the same
quadratic response, but their denominators can differ.

\subsection{Which denominator?}\label{sec:denominator}

We use the $M$ weighted edges once and add $2M$ isolated edges.
If $h_{\rm grp}$ vertices use the merge, the final list has
\[
  \underbrace{3M}_{\text{middle bonds}}
  +\underbrace{(6M-2h_{\rm grp})}_{\text{separate leaves}}
  +\underbrace{h_{\rm grp}}_{\text{triples}}
  =9M-h_{\rm grp}
\]
checks. Isolated edges supply no cubic vertices. Thus $h_{\rm grp}$
is known before we set their weights.

For example, one cubic star contributes nine checks if we leave the
three paths separate, and eight if we merge at its center. The
subtracted product is part of the triple projector. It occupies no
additional slot in the mean.

\clearpage
\section{Completeness}\label{sec:complete}

\subsection{A trial for every address list}

A YES input must yield a YES output even when repair moves many slots.
On the sampling branch \S\ref{proof:bands} supplies one trial
$\bigotimes_B\tau_B$ for the rounded list, within $24\eta$ of its
minimum. We put the same factor $\tau_B$ on every copy of $B$. Each slot
sees its original joint marginal within that band, independently of
its assigned row. Rounding costs at most $\eta$ on either branch,
so $a_1=a+25\eta$ works on every tape.

The band states are chosen jointly, not optimized separately for each
check. In the general case we condition on measurements of whole
blocks and reconstruct the unmeasured exterior on either side of a
cut. For qubit pairs we stop a weak measurement process at a random
time. The algorithm prints the list without preparing the trial state.

The distinction between repeating and sampling the checks matters.
A list of equally many scalar zeros and identities has minimum $1/2$.
Resampling the labels can give only identities, with minimum one.
In our list the multiplicity of each label is fixed; only its
addresses are random.

\subsection{The trial for the printed projectors}

At the weighted stage the comparison in Proposition~\ref{prop:weighted}
uses minima of sums. A trial at the final stage has to pay for all the
new projectors, including the calibration edges. The following
estimate handles both choices of geometry.

Consider a simple bipartite graph of degree at most three with
$M_{\rm p}\ge1$ edges. Each edge $e=ij$ has rational weight
$0<\abs{u_e}\le1/2$ and Pauli product $R_e\in\{X_iX_j,Z_iZ_j\}$.
Each edge gives one path in \S\ref{sec:paths}, so $M_{\rm p}=3M$
when we include the calibration edges. Let $H(z)$ be the sum of the
printed projectors with either grouping rule. After rotation and
compression to the private vacuum, the coefficient of $z^2$ is
\[
 \mathcal W=\sum_e\left(\frac{1+u_e^2}{4}\id+\frac{u_e}{2}R_e\right)
\]
on the old qubits, which we call the data.
Write $Q_{\mathrm{priv}}$ for the all-zero state of the private qubits.
The unitary $U(z)$ of Appendix~\ref{app:projectors} rotates these
qubits together with the old ones in at most five layers.

\begin{proposition}[Quartic error for the projector sum]\label{prop:projectors}
One effective absolute constant $C$ works for both formats.
For any joint state $\omega$ with data marginal $\omega_{\rm data}$,
any data state $\rho$ and $0<z\le1/96$, the unitary $U=U(z)$ satisfies
\[
 \begin{aligned}
 \tr\bigl(H(z)U\omega U^*\bigr)
   &\ge z^2\tr(\mathcal W\omega_{\mathrm{data}})-CM_{\rm p}z^4,\\
 \tr\bigl(H(z)U(\rho\otimes Q_{\mathrm{priv}})U^*\bigr)
   &\le z^2\tr(\mathcal W\rho)+CM_{\rm p}z^4 .
 \end{aligned}
\]
In particular,
$\abs{\lambda_{\min}(H(z))-z^2\lambda_{\min}(\mathcal W)}\le CM_{\rm p}z^4$.
\proofref{proof:projectors}
\end{proposition}

For the upper bound we take a minimizing state of $\mathcal W$ and
the private vacuum. At fixed edge weights both formats have the same
$\mathcal W$. We choose the calibration weights separately because
the two denominators can differ.

An error proportional to $M_{\rm p}z^2$ could consume the entire
quadratic signal. The quartic error instead shrinks by an extra
factor of $z^2$. One choice of tilt therefore works for every graph
size. The algorithm prints the rational projectors; the rotation
only enters the proof.

\clearpage
\section{Soundness}\label{sec:soundness}

\subsection{A state can depend on the addresses}

In each register a whole placement chooses one copy per band and
puts all $T$ repetitions of the \emph{entire} rounded list on those
copies. The minimum of the mean stays unchanged. The sampler draws afresh
for each slot. Before repair the two experiments give that slot
the same marginal address law, including any bias from reduction
modulo $s_B$.

Let $Q_j$ denote the unrepaired effects on the common register,
$N=rTm$ and $F$ the number of deferred slots. Replacing a deferred
effect costs at most one unit in operator order. Thus the repaired
sum dominates
\[
                        \sum_{j=1}^N Q_j-F\id.
\]
The same addresses determine both the sum and $F$. Each deferred slot
hits a block saturated by the first pass. We bound $F$ by the largest
capped charge over sets of such blocks. For each fixed set we estimate
one trace exponential that includes the charge and the operator sum.
The choice of $T$ leaves enough in the exponent to sum over all sets
(\S\ref{proof:moment}).

With probability at least $1-e^{-rm}$ the loss from the rounded
minimum is at most $10\eta$ in the mean, simultaneously for all
states. Including input rounding gives $b_1=b-11\eta$. The direct
branch needs neither repair nor a probability estimate.

\subsection{Why balancing the loads is insufficient}\label{sec:loads}

We repeat the pins of \hyperref[drawing:pins]{Figure~\ref*{fig:pins}}
with $q=d=2$, $a=0$ and $b=\gamma=1/2$. The schedule in \S\ref{sec:bands}
gives $T=197$, $R=14\,697$ and $\Delta=6\,948\,742$. One qubit carries
$m=4RT$ occurrences, $2RT$ of each kind. Its degree is
$11\,581\,236>\Delta$, so the algorithm samples rather than taking
the direct branch.

Each register has $4T$ rows. The first $2T$ rows can share the
$2RT^2$ slots of one kind equally, and the last $2T$ the slots of the
other kind. Every address has positive probability. Each row has load
$RT<\Delta$, so there is no repair. The minimum before rounding drops
from $1/2$ to zero. Even after rounding the trial costs at most $\eta$.

\subsection{No restriction to an encoded subspace}

Excited mediators and invalid wall strings are allowed. The local
rotation and reset estimates charge their possible energy advantage
against their penalties (\S\ref{proof:rotation} and
Appendix~\ref{app:weighted}). For any output state $\sigma$ we apply
Proposition~\ref{prop:projectors} to $\omega=U^*\sigma U$.
The data marginal of $\omega$ is a state even when $\sigma$
is entangled across all paths. Neither
deterministic step adds a failure event.

\section{Complexity and limitations}\label{sec:cost}

\subsection{Which parameters are fixed?}

Only $q,d$ need be fixed to run the algorithms. Fixing $\gamma$ as
well makes both final cuts and the alphabet constant. On the direct
branch we use no random bits. Otherwise let $m_B$ count the occurrences
touching band $B$, counting a check only once even if it reads several
blocks there. The exact fair-bit count is
\[
             rT\sum_{B:s_B>1}m_B\ceil{\log_2 M_B}
               \le rTqm\ceil{\log_2 m}.
\]
Within a slot we use one word per such band and reduce it modulo $s_B$.
At $m=1$ the count is zero. Increasing $r$ adds registers without
increasing the word widths.

\clearpage
\begin{center}
\captionof{table}{Realized sizes, including all penalties and idle signs.
Here $h_{\rm grp}=0$ in the pair row and counts the actual mergers otherwise.}
\label{tab:resources}\par\medskip
\small
\renewcommand{\arraystretch}{1.2}
\begin{tabularx}{\linewidth}{@{}Yll@{}}
\toprule
Stage & Qubits & Checks\\
\midrule
Real list & $m_1/\Delta\le n_1\le 2krm$ & $m_1=m$ or $rTm$\\
Weighted graph & $9\ell_0\le9Lm_1$ & $4\ell_0\le M\le8\ell_0$\\
With isolated edges & $9\ell_0+4M$ & $3M$\\
Final projectors & $9\ell_0+10M$ & $9M-h_{\rm grp}$\\
\bottomrule
\end{tabularx}
\end{center}

\subsection{The cost of a common threshold}\label{sec:calibration}

The weighted cuts can depend on the tape. We fix the final cuts by
adjusting only the isolated edges. Each such edge of weight $u>0$
adds $(1-u)^2/4$ to the minimum of $\mathcal W$. Lowering $u$ from
$1/2$ to $1/128$ increases this contribution. We move as many edges
as possible to $1/128$ without overshooting the target. A binary
search then sets at most one intermediate weight. The target uses
the actual denominator $D=9M-h_{\rm grp}$, not the upper bound $9M$.

The target midpoint is $13D/192$. In quadratic units each promise
margin starts at least $gM/2$. The grid error costs at most $gM/16$,
even when $gM<1$. We choose the largest dyadic power $z\le1/96$ with
$3Cz^2\le g/16$, where $C$ is the constant in
Proposition~\ref{prop:projectors}. The quartic error then costs at most
another $gM/16$. The resulting thresholds for the printed mean are
\[
  A=z^2\left(\frac{13}{192}-\frac{g}{24}\right),\qquad
  B=z^2\left(\frac{13}{192}+\frac{g}{24}\right).
\]
Their separation $z^2g/12$ is independent of the grouping count.
Appendix~\ref{proof:calibration} proves the calibration range.

\subsection{How large are the constants?}

For a numerical example, suppose $q=d=2$ and $\gamma=1$.
This extreme gap forces $a=0$, $b=1$. In the NO case $H=\id$, so
the positive operators $\id-h_j$ sum to zero and each $h_j=\id$.
The opposite pins of \S\ref{sec:loads} illustrate the difficulty at
$\gamma=1/2$. For the unit gap the schedule gives
\[
  k=2,\quad T=50,\quad W=206,\quad R=123,\quad\Delta=14\,760.
\]
Indeed $122<(129/128)^{618}<123$. Before routing, let $n$ count
the old qubits and mediators, $p$ the pair occurrences, and $f$ the
occupied site--axis labels. Since $n_1\le4rm$ and $m_1\le50rm$,
we can use the bounds in Appendix~\ref{app:weighted} with room to spare.
We allow $259$ new sites and $426$ pairs per occurrence in place of
$257$ and $424$, respectively. This gives
\[
  n\le12\,954rm,\qquad p\le21\,300rm,\qquad f\le2n\le25\,908rm.
\]
Thus $\ell_0=n+4p+f$ and $M=6n+30p+9f\le949\,896rm$.
The grouped count $9M-(3f+6p)=54n+264p+78f$ has positive coefficients.
In either row there are at most $10\,615\,518rm$ qubits; the two
check bounds are respectively $8\,549\,064rm$ and $8\,343\,540rm$.

At these parameters the earlier construction allocated $2^{8210}$ slots
per occurrence per register. The present schedule uses $50$ on the
sampling branch and does not replicate on the direct branch.
Section~\ref{sec:slot-comparison} derives the earlier count. The
comparison concerns replication, not the final number of projectors.

\clearpage
\subsection{From the input string to the output list}

The machine counts bits before drawing them. It computes the local
numerical data rather than enumerating the alphabet. It never writes
a matrix for the full input or even for a whole chain of spins.
At fixed $q,d$, the bit lengths of the large integer scales are
$O(1/\gamma)$, despite their magnitudes. Appendix~\ref{app:assembly}
accounts for parsing, precision, indexing, the final rational cuts
and writing the explicit list. The size of an address is not included
in the bound on a matrix entry.

\subsection{Composing the reductions}

If a first reduction produces a correct classical instance with
probability at least $1/2+\eps$, the conversion retains that entire
probability on YES inputs. On NO inputs the lower bound is
$(1/2+\eps)(1-e^{-r})$. The repetition count can be chosen from
$\eps$ alone, without changing the target problem.
Appendix~\ref{app:equivalence} sums over all correct first outputs.

\section{Open problems}\label{sec:open}

\subsubsection*{Intermediate degree}
The final degree is two or three, but the general intermediate
allowance $\Delta$ is exponential in $1/\gamma$ at fixed locality
and dimension. Can a polynomial intermediate degree suffice while
keeping the simultaneous NO bound and the same output sizes?

\subsubsection*{Size of the guaranteed gap}
Can one guarantee a polynomial fraction of the input gap with
either final geometry? Even the absolute constant in the final
rotation is costly. In Appendix~\ref{proof:projectors},
$C\ge(100\cdot4^6\cdot9\cdot3^{2\cdot4^6})^2$, hence
$576C>10^{7833}$ by integer comparison. Our chosen cuts satisfy
\[
                 B-A=z^2g/12\le g^2/(576C)<10^{-7833}.
\]
This bounds the separation of our chosen cuts, not the energy difference
between instances or the gap attainable by other constructions.

\subsubsection*{Deterministic placement}
Can one choose addresses in polynomial time that control both the
operator deviation and the cost of repair?
\hyperref[drawing:pins]{Figure~\ref*{fig:pins}} shows why exact
load balance alone does not suffice.

\subsubsection*{A universal alphabet}
Can the same finite projector alphabet serve all input localities,
dimensions and constant gaps? Our rounding mesh and leaf tilt depend
on the family, even though the algorithm is uniform in the gap.

\subsection*{Formalization and disclosure}
The accompanying Lean~4 library proves Theorems~\ref{thm:normal}
and~\ref{thm:easy}, the joint spectral bound on one tape and
Corollary~\ref{cor:queries} in the stated circuit model. It also proves
the success bound under the approximation hypothesis in
\S\ref{sec:query-implementation}. For Corollary~\ref{cor:equivalence}
it proves the finite probability calculation and reverse inclusion.
The quantum interpretation and the decision consequence are arguments
in Appendix~\ref{app:equivalence}.

The kernel checks proofs against their formal statements. The proofs
use propositional extensionality, classical choice and quotient soundness.
The accompanying correspondence guide links the statements to this
article and records differences in the proofs.

GPT 6.3 Astra assisted with the arguments, formalization, writing,
figures and checks. Gemini 4 Neon also assisted with the fixed-query
formalization and checks. The reviews reported here were automated;
we claim no independent human peer review.

\clearpage
\appendix
\section{Proof of Proposition~\ref{prop:relocation}: relocation by degree bands}
\label{app:relocation}

The two directions use alignment in different ways.  For YES we find
one state that factors across bands, before drawing any addresses.
For NO we compare the expected random sum with placements of the
whole rounded list.  A joint exponential moment then pays for both the
spectral deviation and the slots moved in repair.

\subsection{Qubit blocks and rounding}
Use the parameters of Proposition~\ref{prop:relocation} and write
$e_{\mathrm{in}}$ for the minimum of the input mean.  Take the direct
branch if $q=1$ or if every \emph{input} degree is at most $\Delta$.
Here $q$ is the family parameter, not the largest arity observed.
There is no energy test.

If $q=1$, first group the nonscalar occurrences by site.  For a group
of size $c$ replace each of its tables by their arithmetic mean $A$,
on a separate fresh site of the original dimension for each occurrence.
Leave scalars separate.  The old contribution at that site was $cA$;
the sum on the fresh sites has minimum $c\lambda_{\min}(A)$ as well.
Indeed the lower bounds add, and a product of minimizing states attains
the sum.  This argument applies across groups and does not require the
original checks at a single site to commute.  The count remains $m$.

For each active site let $V$ embed its computational basis in a block of
$\ell$ qubits.  Decode a block by the channel
\[
 \tau\longmapsto V^*\tau V+
 \tr\bigl((\id-VV^*)\tau\bigr)\ket{0}\bra{0},
\]
where $\ket{0}$ is a valid basis vector.  The Kraus operators are $V^*$
and $\ket{0}\bra{x}$ for each invalid basis word $x$.  Pull the checks
back by the adjoint of the product of these channels.  Every block state,
including one entangled across blocks, has the energy of its decoded
state, and embedding an input state recovers its energy.  Thus the
minimum is unchanged.  The adjoints preserve the effect inequalities
and rational real and imaginary parts.

Declare all $\ell$ qubits of each incident data block, even for identity
factors.  Give each scalar occurrence a distinct private block label
but declare just \emph{one} qubit, at offset zero, with the scalar times
the identity.  Discard idle positions.  Order the active block labels
by site, followed by private labels in occurrence order.  Each of the
$m$ supports now meets between one and $q$ blocks and contains at most
$k$ qubits.  A block has at most $\ell$ active qubits and hence dimension
at most $d_{\rm blk}=2^\ell$.

Put $u_0=\eta/2$.  Round both components of the entries of each local
matrix $h$ to the nearest point of the dyadic grid in $[-1,1]$ of mesh
$2^{-p}$, taking the smaller point at a tie, where
\[
 p=1+\floor{\log_2\ceil{2\cdot 2^k/u_0}}.
\]
Take the Hermitian part $B$ of the result.  Each entry error is at most
twice the mesh, so the absolute row sums give $\norm{B-h}\le u_0$.
Use
\[
 h'=\frac{B+u_0\id}{1+2u_0},\qquad
 \norm{h'-h}\le
 \frac{\norm{B-h}+u_0\norm{\id-2h}}{1+2u_0}\le\eta.
\]
Indeed $-u_0\id\preceq B\preceq(1+u_0)\id$, so $h'$ is a positive
contraction.  The new checks range over a finite set depending only on
$q,d,\gamma$.  Denote their mean by $H$.  Then
$\abs{e(H)-e_{\mathrm{in}}}\le\eta$.

In the direct case take $H$ itself as the data list, with $m_1=m$
and no random bits.  Its degrees are at most $\Delta$: they are at
most one in the unary case, and otherwise the original incidences
were preserved, with one new incidence per private qubit.  It remains
only to apply the local signs below.  Until then consider the sampled
case, so $q\ge2$.

\subsection{A trial state on degree bands}\label{proof:bands}
Let $d_i$ count occurrences meeting block $i$, and $c_{ij}$ those
meeting both $i$ and $j$ for $i\ne j$.  Thus $d_i>0$ and
$\sum_i d_i\le qm$.  Write $b_*=(129/128)^3$ for $q=d=2$ and $b_*=2$
otherwise.  At an integer shift $0\le s<W$ define
\[
 l_i=\floor{\log_{b_*}d_i},\qquad
 l_i+s=W B_i+y_i,\quad 0\le y_i<W,\qquad x_i=W-1-y_i .
\]
Group by $B_i$.  Degrees in one band have ratio less than
$b_*^W\le R$.  For $B_j<B_i$, put $g=l_i-l_j$.  Then
\[
 g\ge1,\qquad x_j+y_i\le g-1,\qquad
 c_{ij}\le d_j\le d_i b_*^{1-g}.
\]
Indeed $g=W(B_i-B_j)+y_i-y_j$ and
$b_*^{l_v}\le d_v<b_*^{l_v+1}$.  For fixed levels $l_j<l_i$ at
most $g$ shifts separate the pair: some integer in $(l_j,l_i]$ must
be congruent to $-s$ modulo $W$.

In each case below we give a rational score $C_s$ and choose the
\emph{first} shift minimizing it.  We show
\[
 \sum_{s=0}^{W-1} C_s\le 24\eta Wm,\qquad
 \min_{\tau=\bigotimes_B\tau_B} m\tr(H\tau)\le me(H)+C_s
\]
for the selected partition in the second inequality.  The minimum
over band densities exists by compactness and continuity.  In
particular one band product has mean cost at most $e(H)+24\eta$.
The measurements used to prove existence are not performed by the
algorithm.  Throughout, $\norm{\cdot}_2$ on matrices denotes the
Hilbert--Schmidt norm.

\subsection{The general score}
Suppose $(q,d)\ne(2,2)$.  Put
\[
 H_* = 2\ceil{\log_2(2q\,d_{\rm blk}\,3^{4\ell-2})},\qquad
 z_i=\min(x_i,y_i),\qquad p_i=q^{-1}2^{-\floor{z_i/(4q)}} .
\]
Through \S\ref{proof:insertions} we order the blocks of each occurrence by increasing
level $l_i$, breaking ties by index $i$.  This order determines
positions and intervals without changing the tensor order of the
stored local matrix.  For $j$ preceding $i$ let $h$ be their distance in
\emph{positions}, so consecutive blocks have $h=1$.  Mark the
occurrence if some pair with $B_j<B_i$ has $g\le H_*h$.
Let $N_s$ count marked occurrences.  In each unmarked occurrence,
for every pair with $B_j<B_i$, put
\[
 u=g-1\ge H_*h,\qquad U_{ij}=2^{-h-\floor{u/8}} .
\]
The distance in $U_{ij}$ is local to that occurrence.  Let $U_s$
sum these weights with multiplicity.  Our score is
\[
 \begin{aligned}
 C_s&=M_s+N_s+U_s+E_s/4,\\
 M_s&=\tfrac34\sum_i d_i p_i,\qquad
 E_s=\tfrac92(1-1/d_{\rm blk})\sum_i d_i2^{-\floor{y_i/8}} .
 \end{aligned}
\]

First bound the sum over shifts.  For each block, $x_i$ and $y_i$
each run once through $0,\ldots,W-1$.  Grouping consecutive offsets
in groups of $b$ gives $\sum_{y\ge0}2^{-\floor{y/b}}=2b$ for positive
integers $b$.  Using both ends for $p_i$ gives $\sum_s p_i\le16$.
Consequently
\[
 \sum_s M_s\le12qm,\qquad
 \sum_s E_s\le72(1-1/d_{\rm blk})qm.
\]
For a pair with $g>0$ the sum of its insertion weights is at most
$2^{-h}g2^{-\floor{(g-1)/8}}\le8\cdot2^{-h}$, since
$g\le8(1+\floor{(g-1)/8})$ and $1+n\le2^n$ for integers $n\ge0$.
Summing $\sum_{h\ge1}2^{-h}=1$ over the possible predecessors at
each position gives $\sum_s U_s\le8qm$.

For one occurrence take the union of the nonempty integer intervals
$(l_j,l_i]$ with $g\le H_*h$.  Its residues, negated modulo $W$,
cover all shifts marking that occurrence.  Choose an inclusion-minimal
subfamily with the same union.  At most two of its intervals cross
any fixed gap between consecutive positions.  In fact, among three
crossing that gap take one with least starting level and one with
greatest ending level.  They overlap or abut by the ordering of the
levels, even at a tie, and together cover the third.  If the two
extremes coincide, that interval alone covers the others.  Either
case contradicts minimality.  Thus the sum of position distances in
the subfamily is at most $2(q-1)$, and
$\sum_s N_s\le2H_*(q-1)m$.  Altogether
\[
 \sum_s C_s\le\bigl[2H_*(q-1)+(38-18/d_{\rm blk})q\bigr]m\le24\eta Wm .
\]

\subsection{Measuring whole blocks}
Fix the chosen shift and a ground state $\rho$ of $H$.  On each
qubit independently choose a uniform Pauli axis and measure its sign,
keeping \emph{both} axis and sign.  For outcome $y$ let $P_y$ be its
rank-one eigenprojection.  The six effects are $P_y/3$.  Write $Y_S$ for the
outcomes on all qubits of blocks in $S$.  They are marginals of one
product measurement on $\rho$; they need not be independent.

For an observed history use the normalized postmeasurement state,
applying the tensor product of $P_y/\sqrt{3}$ over observed
qubits and identity elsewhere.  Its normalizing mass is
the Born probability.  On a history of mass zero use the prior state,
and likewise use the prior law for a conditional draw on a null
cylinder.  Write $\rho_{A\mid S}$ for the conditional density on
unread blocks $A$, suppressing the observed values.  The conditional
outcome laws there are precisely those of this density.  On positive
histories averaging any further observation recovers the previous
density on still unread blocks, by completeness of the effects.

Choose $t$ uniformly in $[1/2,1]$ and, given $t$, include blocks
independently in a mask $S$ with probabilities $tp_i$.  After
observing $Y_S$, take the product over bands of the postmeasurement
state's band marginals.  This defines one density for all checks,
even on null histories.  A marked occurrence or one meeting $S$
costs at most one extra.  The expected number meeting $S$ is at
most $\sum_i d_i\E[t]p_i=M_s$.  For a disjoint occurrence, before
splitting into bands its conditional cost averages to the original
cost.  We must bound the increase from splitting on disjoint,
unmarked occurrences.

We shall use the following budget for each fixed block $i$.  Now let
$0\le t\le1$ and draw a mask $S'$ with rates $tp_v$, excluding
$i,j$.  For $j\ne i$ set
\[
 V_{ij}(t)=\E\norm{\rho_{i\mid S'\cup\{j\}}-\rho_{i\mid S'}}_2^2,
 \qquad B_{ij}=\int_0^1 p_j V_{ij}(t)\,dt .
\]
The expectation includes the outcomes.  With only $i$ excluded,
let $F_i(t)$ be the expected conditional purity at $i$, that is,
the expectation of $\tr(\rho_{i\mid S'}^2)$ for this new mask.  As a
function of separate retention probabilities it is multilinear.
Its partial derivative in coordinate $j$ is the include-minus-exclude
purity difference.  Given the other observations, the earlier
density is the mean of the later one, so expansion of the squared
norm identifies this difference in expectation with $V_{ij}(t)$.
The chain rule and the dimension bound give
\[
 F_i'(t)=\sum_{j\ne i}p_j V_{ij}(t),\qquad
 \sum_{j\ne i}B_{ij}=F_i(1)-F_i(0)\le1-1/d_{\rm blk} .
\]

\subsection{Reconstruction on a position interval}
For a qubit put $D_y=3P_y-\id$.  These matrices have trace one and
trace norm three.  Expanding in the identity and the three Pauli
matrices gives
\[
 \sum_y\tr(\sigma P_y/3)D_y=\sigma .
\]
Tensoring this linear identity recovers any joint density, with all
its correlations, by averaging the tensor of the duals against its
outcome law.

Fix a disjoint, unmarked occurrence with ordered block set $A$, and
fix a positive history $Y_S$.  Write $\mu$ for the conditional outcome
law on $A$ and $\nu$ for the product of its band marginals.  The latter
is the law of the trial on $A$.  We extend the local effect $h_A$ by
identity on any unused qubits of these blocks and express it in the
same $(l_i,i)$ order as the duals in the centered test
\[
 F(w)=\tr\left((h_A-\tfrac12\id)\bigotimes_{v\in A}D_{w_v}\right),
\]
where $D_{w_v}$ is itself the tensor over the qubits of block $v$.
Thus $\E_\nu F-\E_\mu F$ is the cost increase.  Bounding the test
on all of $A$ at once would lose a factor exponential in the full
arity.  Instead we average its exterior at each change of kernel.

At a pivot $i$ let $P$ be its strict prefix, $C$ the part of $P$
in its band and $Q$ its strict suffix.  For $C\subseteq J'\subseteq P$
write $G_i(J')=\E F(x,y,z)$ for the successive draws
\[
 x\sim\mu_P,\qquad
 y\sim\mu_i(\,\cdot\mid x_{J'}),\qquad
 z\sim\nu_Q(\,\cdot\mid x_C,y).
\]
The subscripts specify which marginal to draw, after conditioning
as indicated.  Starting with $\nu$, replace its kernels by true
kernels from left to right.  A true prefix of positive mass has
positive mass on each band slice, hence under $\nu$.  Given such
a prefix, all bands represented in $P\setminus C$ are finished;
their factors cancel from the conditional law under $\nu$.
The pivot kernel there is $\mu_i(\,\cdot\mid x_C)$ because $\nu$
and $\mu$ agree on the current band.  It follows that just before
the replacement the expectation is $G_i(C)$.  Just after, the
extended prefix is true, so the same positive-mass argument
through $i$ gives the continuation in $G_i(P)$.  Thus
\[
 \E_\nu F-\E_\mu F=\sum_{i\in A}\bigl(G_i(C)-G_i(P)\bigr).
\]
This includes the first and last pivots with the empty draws
interpreted in the usual way.

Starting with $C$, insert lower-band predecessors nearest first.
A same-band predecessor is already present and causes no change.
For an insertion of $j$, the old and new conditioning sets are the
position intervals $J=(j,i)$ and $U=[j,i)$, respectively, and
$C\subseteq J$.  In both expectations first draw $x_U$ from $\mu_U$.
For either kernel the remaining prefix is drawn from
$\mu_{P\setminus U}(\,\cdot\mid x_U)$, \emph{not} conditioned on the
pivot.  This follows by factoring $\mu_P$ and observing that the
pivot law reads only $x_U$ or its restriction to $J$.  For fixed
$x_U,y$ the right draw reads only $x_C,y$.  Thus, writing
$\Phi(x_U,y)$ for the test averaged over those two independent
exterior draws, the change is
\[
 G_i(J)-G_i(U)=
 \E_{x_U\sim\mu_U}\sum_y
 \bigl(\mu_i(y\mid x_J)-\mu_i(y\mid x_U)\bigr)\Phi(x_U,y).
\]
The two exteriors reconstruct separately to densities: on the left,
the true unread marginal before $j$ given $x_U$; on the right, the
remaining current band given $x_C,y$ tensored with the later band
marginals.  For an impossible right history use the prior suffix of
the band product, still a density.  No division by
a zero mass is required.  In particular the free left exterior need
not factor into blocks, and we assert no positivity for a hybrid
law reconstructed on the entire occurrence.

Only the duals on the closed interval $[j,i]$ remain fixed, on at
most $\ell(h+1)$ qubits.  Since the exterior densities have trace norm
one and $\norm{h_A-\id/2}\le1/2$, trace duality gives
$\abs{\Phi(x_U,y)}\le3^{\ell(h+1)}/2$.  The full $\ell^1$ distance
of the two pivot laws is at most the trace norm of the difference
of their densities: apply the measurement to its positive and
negative parts and sum.  This norm is at most $\sqrt{d_{\rm blk}}$ times the
Hilbert--Schmidt norm.  For a fixed mask $S$ disjoint from $A$, put
\[
 X=\norm{\rho_{i\mid S\cup U}-\rho_{i\mid S\cup J}}_2,\qquad
 c_h=\tfrac12 3^{\ell(h+1)}\sqrt{d_{\rm blk}} .
\]
The insertion then costs at most $c_h\E[X\mid S]$ on average over
outcomes.  Indeed, drawing $Y_S$ and then $x_U$ conditionally
restores their joint law under the original measurement.  We set
$X=0$ on masks meeting $A$.

\subsection{Paying for insertions}\label{proof:insertions}
Fix $t\in[1/2,1]$ and a mask pattern outside $A$.  In the experiment
for $V_{ij}(t)$ require the retained set inside $A$ to equal $J$,
with $i,j$ already excluded.  The change after measuring $j$ then
has exactly the squared-increment law used for $X^2$ on the disjoint
trial, by marginalization of the same measurement.  The disjoint
mask probability divided by that pattern probability inside $A$ is
\[
 (1-tp_i)(1-tp_j)\prod_{v\in J}\frac{1-tp_v}{tp_v}
 \le\prod_{v\in J}\frac{2}{p_v}.
\]
All other terms of $V_{ij}(t)$ are nonnegative.  We sum over the
outside masks, integrate with density two on $[1/2,1]$ and extend
the upper bound to $[0,1]$.  Averaging over $t$, the mask and the
outcomes thus gives
\[
 \begin{aligned}
 \E X^2&\le
 \frac{2}{p_j}\prod_{v\in J}\frac{2}{p_v}\, B_{ij}
 =(2q)^h 2^{e_{ij}}B_{ij},\\
 e_{ij}&=\sum_{v\in U}\floor{z_v/(4q)}\le\floor{u/4}.
 \end{aligned}
\]
Indeed a block between the endpoints either lies below $B_i$,
so its distance to its upper edge is at most $u$, or lies in $B_i$,
so its lower-edge distance is at most $u$.  There are $h\le q$
positions in $U$.  Each contributes one inverse rate, regardless of
the number of qubits observed there.

We linearize the cost \emph{before} averaging:
\[
 c_h X\le U_{ij}+\frac{c_h^2 X^2}{4U_{ij}} .
\]
For $h\ge1$ we have
\[
 c_h^2(4q)^h
 \le \tfrac92(2q\,d_{\rm blk}\,3^{4\ell-2})^h
 \le \tfrac92\,2^{H_*h/2}.
\]
The first inequality is equality at $h=1$; increasing $h$ multiplies
the left side by $4q3^{2\ell}\le2q\,d_{\rm blk}\,3^{4\ell-2}$.  Put
$f=\floor{u/8}$.  Since $H_*h/2+e_{ij}+2f\le u$, we obtain
\[
 \begin{aligned}
 c_h\E X
 &\le U_{ij}+\tfrac14 c_h^2(4q)^h 2^{e_{ij}+f}B_{ij}\\
 &\le U_{ij}+\tfrac98\,2^{u-\floor{u/8}}B_{ij}.
 \end{aligned}
\]
For a fixed ordered block pair, $u$ and $B_{ij}$ are common to all
its occurrences, though their position distances may differ.  Even
counting marked occurrences, the multiplicity is at most
$c_{ij}\le d_j\le d_i2^{-u}$.  Also $y_i\le u$.  The second terms
therefore sum to at most
\[
 \tfrac98\sum_i d_i 2^{-\floor{y_i/8}}
                     \sum_{j\ne i}B_{ij}\le E_s/4 .
\]
The first terms sum to $U_s$.  For a fixed mask $S$ we sum the hit
and marking indicators and the bounds $c_h\E[X\mid S]$ over all
occurrences.  Averaging over $t$ and $S$ turns each insertion bound
into $c_h\E X$, so the expected total is at most $C_s$.  Some mask
therefore has total charge at most $C_s$.  For that mask a history
minimizing the \emph{total} trial cost achieves at most its conditional
average.  The trial is a band product on every history, so even
a null minimizing history is harmless.  This gives one state of
sum cost at most $me(H)+C_s$.

\subsection{The two-qubit score}
Now suppose $q=d=2$.  Each active block is exactly one qubit, including
the private ones.  Set $\xi=129/128$, so $b_*=\xi^3$, and put
\[
 p_j=\tfrac{12}{5}\xi^{-2x_j},\qquad v_i=\xi^{-2y_i},\qquad
 u=\tfrac25 .
\]
Here the $p_j$ are rates, not probabilities.  Use the score
\[
 C_s=\frac1{12}\sum_j d_jp_j+
      \frac u2\sum_i d_i v_i+
      \frac1{2u}\sum_{B_j<B_i}\frac{c_{ij}^2}{d_i v_i p_j}.
\]
Each of the first two terms sums over shifts to at most $26m$:
use $\sum_i d_i\le2m$ and
$\sum_{x\ge0}\xi^{-2x}=(1-\xi^{-2})^{-1}<65$.
For a separated pair, $x_j+y_i\le g-1$ gives
\[
 \frac{d_j}{d_i v_i p_j}
 \le\tfrac5{12}\xi^{-3(g-1)+2(x_j+y_i)}
 \le\tfrac5{12}\xi^{1-g}.
\]
Use $c_{ij}^2\le d_j c_{ij}$ and at most $g$ separating shifts.
By consecutive ratios the maximum of $g\xi^{1-g}$ over positive
integers is $128\xi^{-127}<48$ (equivalently
$8\cdot128^{127}<3\cdot129^{127}$ for the strict bound).
The sum of $c_{ij}$ oriented by $l_j<l_i$ is at most $m$, since
each occurrence has at most two sites.  Thus the last term sums to
at most $(25/48)48m=25m$.  This gives $\sum_s C_s\le77m\le24\eta Wm$.

\subsection{A weak measurement at a triangular time}
Fix the minimizing shift.  Start at a ground state of $H$, write
$P=\sum_j p_j>0$, and choose an integer $N>P$.  At each of $N$
steps choose $j$ with probability $p_j/P$ and an independent uniform
axis $A\in\{X,Y,Z\}$.  With $h=\sqrt{P/N}<1$ and
$P_\sigma=(\id+\sigma A)/2$ for $\sigma=\pm1$, use at $j$
\[
 K_\sigma=\sqrt{\frac{1+h}{2}}P_\sigma+
           \sqrt{\frac{1-h}{2}}P_{-\sigma},\qquad
 K_\sigma^*K_\sigma=(\id+\sigma h A)/2.
\]
At the current joint density $\rho$, the sign has probability
$\pi_\sigma=\tr(K_\sigma\rho K_\sigma^*)>0$, and the new density
is $K_\sigma\rho K_\sigma^*/\pi_\sigma$, with identities on the
other sites understood.  Keep the site, axis and sign in the history.
Sites and axes are drawn afresh, but even on a repeated site the
sign is drawn from the updated state.

For $i\ne j$ set
\[
 C_{ij}=\rho_{ij}-\rho_i\otimes\rho_j,\qquad
 V_{ij}=\tfrac23\norm{C_{ij}}_2^2,\qquad V_{ii}=0 .
\]
For a fixed axis let $a'=\tr(A\rho_j)$ and
$L_A=\tr_j((\id\otimes A)C_{ij})$.  Taking the partial trace on
the measured site gives
\[
 \pi_\sigma=(1+\sigma ha')/2,\qquad
 \rho_i^\sigma-\rho_i=\frac{\sigma h L_A}{1+\sigma ha'} .
\]
Indeed both Kraus factors may be cycled together on the traced
factor.  The conditional mean at $i$ is unchanged, so the expected
purity gain is the mean squared change,
\[
 \sum_\sigma\pi_\sigma\norm{\rho_i^\sigma-\rho_i}_2^2
   =\frac{h^2\norm{L_A}_2^2}{1-h^2(a')^2}.
\]
As $\tr_j C_{ij}=0$, Pauli expansion gives
$C_{ij}=\tfrac12\sum_A L_A\otimes A$ and
$\sum_A\norm{L_A}_2^2=2\norm{C_{ij}}_2^2$.  Averaging the axes
therefore gives gain at least $h^2 V_{ij}$.

For $j=i$ the local mean need not be unchanged.  Factor
$\rho_i=S_i S_i^*$ and compare the two Gram matrices of $K_\sigma S_i$.
The normalized matrices $S_i^*K_\sigma^*K_\sigma S_i/\pi_\sigma$
have the same purities as the updated densities at $i$, by cyclicity.
Their mean is $S_i^*S_i$, with the original purity.  Convexity of the
squared Hilbert--Schmidt norm proves nonnegative expected gain
also in this case.  Write $V_{ij}(t)$ for the statistic after $t$
steps.  Since $(p_j/P)h^2=p_j/N$, telescoping purities from time
zero to time $N$ and using $1/2\le\tr(\rho_i^2)\le1$ yields,
for each $i$,
\[
 \frac1N\sum_{t=0}^{N-1}\sum_{j\ne i}p_j\E V_{ij}(t)\le\tfrac12 .
\]

Independently choose a time $0\le t<N$ with probability $f_t/N$,
where $f_t=2(N-t)/(N+1)$.  Summing integers and their squares gives
\[
 \frac1N\sum_t f_t=1,\qquad
 \frac1N\sum_t tf_t=\frac{N-1}{3},\qquad
 \frac1N\sum_t f_t^2=\frac{2(2N+1)}{3(N+1)}<\frac43 .
\]
Forgetting the sign mixes the identity channel with conjugation by
$A$ in proportion
$\lambda=(1-\sqrt{1-h^2})/2$ for the latter: the diagonal blocks
in the axis basis are unchanged and the off-diagonal ones acquire
the factor $\sqrt{1-h^2}=1-2\lambda$.  Conjugation leaves disjoint
checks unchanged, and each incident cost can increase by at most
one.  At any history the expected increase in sum cost in one step
is therefore at most $\lambda\sum_jd_jp_j/P$.  Summing up to the
chosen time, the expected increase before splitting is at most
\[
 \frac{(N-1)\lambda}{3P}\sum_jd_jp_j
 =\frac{1-1/N}{6(1+\sqrt{1-P/N})}\sum_jd_jp_j .
\]

At that time take one product of the current band marginals.  Scalars,
single-site checks and pairs in a common band have unchanged costs.
For a pair in distinct bands orient $i$ higher and $j$ lower, permuting
the local tensor factors with the table if necessary.  The traceless
Hermitian difference $C_{ij}$ costs at most
$\norm{C_{ij}}_1/2\le\norm{C_{ij}}_2=\sqrt{3V_{ij}/2}$
against any effect.  For $a_{ij}=d_i v_i p_j>0$ use
\[
 f_t c_{ij}\sqrt{3V_{ij}(t)/2}
 \le u a_{ij} V_{ij}(t)+\frac{3f_t^2c_{ij}^2}{8u a_{ij}} .
\]
Sum over separated pairs, take history expectations and average
uniformly over $t<N$ (the time weight is already included).
Extending only the first term to all distinct pairs, the unweighted
purity bound gives at most $(u/2)\sum_i d_i v_i$, including
same-band pairs in this estimate.  In the second term the factor
$3/(8u)$ times the mean square of $f_t$ is at most $1/(2u)$.
These are precisely the last two charges in $C_s$.

For every $N>P$ the expected sum cost of this trial bounds the
minimum over band products from above.  The trial can depend on
$N$, but the minimum over band products is independent of $N$.
Letting $N$ tend to infinity in the scalar disturbance coefficient
gives $1/12$, proving the score bound without taking any limit of
measurement histories.

\subsection{Whole copies, placement and repair}
Use the selected partition in each of $r$ disjoint registers.  For
every occupied band $B$ set
\[
 M_B=\max_{i\in B}d_i,\qquad s_B=\ceil{M_B/R}.
\]
Allocate $s_B$ copies of the entire band in each register.  Since
$M_B\le R d_i$ for every $i\in B$, we have $1\le s_B\le d_i$.
A copied block is specified by its register, its original block and
its copy index $0,\ldots,s_B-1$.  Let $\mathcal V$ be the set of
all copied blocks.  Charge all $\ell$ offsets even for private blocks:
only offset zero of such a block is used, and the others carry
identities.  The number of data qubits before compaction is
\[
 n'=\ell\abs{\mathcal V}
    =r\ell\sum_B s_B\abs{B}\le r\ell\sum_i d_i\le krm .
\]

Make $N=rTm$ slots, in lexicographic order of register, original
occurrence and repetition within that occurrence.  In each slot
take its distinct touched bands in increasing order.  Read one
consecutive little-endian binary word per such band, of width
\[
 w_B=\begin{cases}
 0&s_B=1,\\
 \ceil{\log_2 M_B}&s_B>1 .
 \end{cases}
\]
Reduce this word, interpreted as zero if empty, modulo $s_B$.
In particular the lower bands occupy the low bits of the packed
slot word, and the reduction is applied to the extracted digit.
Use the resulting index for \emph{every} incident block in $B$,
keeping the original local order, offsets and table.  If $m_B$
occurrences touch $B$, the exact bit count is
\[
 rT\sum_B m_Bw_B\le rTqm\ceil{\log_2 m}.
\]
Splitting the fair tape is a bijection onto the product of the
word spaces, including singleton spaces.  Raw slots are independent;
the reduced labels need not be uniform.  Each label has probability
at most $1/s_B+1/M_B$: for $s_B>1$ it has at most
$\ceil{2^{w_B}/s_B}$ preimages, and for $s_B=1$ the bound is
immediate.  A copy of $i\in B$ in a fixed register therefore has
expected raw load at most
\[
 Td_i(1/s_B+1/M_B)\le(R+1)T .
\]

Write $Q_j$ for the raw effect of slot $j$ on the whole space and
$\mu_j=\E Q_j$.  For comparison, draw just one label per occupied
band in each register by the same law, independently, and place all
its slots using those labels.  Each slot has the same marginal law
as before.  In a register the selected blocks give an embedding of
the original rounded list, repeated $T$ times; on any joint state
the selected marginal is a state on the original qubits.  Summing
the resulting lower bounds and averaging gives
\[
                    \sum_{j=1}^N\mu_j\succeq Ne(H)\id .
\]
This comparison uses equality of slot means, not equality of the
two joint laws.

In a first pass keep a raw slot if all its copied blocks currently
have load less than $\Delta$, incrementing their loads; otherwise
defer the slot without incrementing any load.  In a second pass,
again in slot order, reinsert each deferred slot in its own register.
For each touched band take the least index with room simultaneously
for all its incident blocks, and update the loads for the whole slot.
Indeed while a slot meeting $i\in B$ is pending, the number of full
indices for that block is at most
\[
 \frac{Td_i-1}{\Delta}<\frac{TRs_B}{\Delta}\le\frac{s_B}{q}.
\]
The pending incidence gives strict inequality even when
$\Delta=qRT$.  The union of at most $q$ forbidden sets cannot
exhaust the band.  Every slot is thus placed and the degree of
every data qubit is at most $\Delta$.

Let $F$ be the number deferred, $Z=\sum_jQ_j$ the raw sum, and
$H_{\mathrm c}$ the repaired mean.  Since each replaced effect lies
between zero and the identity, on every tape
\[
                   NH_{\mathrm c}\succeq Z-F\id .
\]
For YES take the band product constructed above.  In each register
put its factor $\tau_B$ on every copy of $B$, taking a tensor product
over registers, bands and copies and filling idle offsets arbitrarily
with separate states.  Each slot sees the original trial marginal,
since it uses one joint copy per band even after repair.  Every
occurrence appears $rT$ times, so the trial mean is unchanged.
On a YES input it is at most $a+\eta+24\eta=a_1$ on every tape.

\subsection{A joint moment for repair and spectral error}\label{proof:moment}
Assume now that the input is NO.  Write $c=b-\eta$ and
$\beta=10\eta$, so $\sum_j\mu_j\succeq Nc\id$ and $c-\beta=b_1$.
We work with the independent raw slots throughout.

For a fixed $S\subseteq\mathcal V$ let $v_j=v_j(S)$ count the
copied blocks of $S$ hit by raw slot $j$.  Put
\[
 \begin{aligned}
 &w(0)=0,\quad w(1)=1,\quad w(2)=8/5,\quad w(v)=2\quad(v\ge3),\\
 &\alpha=4/5\quad(q=2),\qquad \alpha=2/q\quad(q\ge3).
 \end{aligned}
\]
For integers $0\le v\le q$, $w(v)\ge\alpha v$, and one or more
hits cost at least one.  Let $S_*$ be the set of blocks saturated
\emph{between} the passes.  Every deferred slot hit at least one
of them, since kept loads never decreased.  The kept slots
contributed exactly $\Delta\abs{S_*}$ hits there.  Hence
\[
 F\le\max_{S\subseteq\mathcal V}
         \left(\sum_j w(v_j(S))-\alpha\Delta\abs{S}\right).
\]
We will sum over all possible sets before taking expectations, not
condition on the saturated set.

Take $t=4\beta=5\gamma/8$.  We need the affine estimate
\[
                    e^{tw(v)}\le1+(e^t-1)v.
\]
It is exact at zero and one.  For two hits, $x^{8/5}\le2x-1$ on
$[1,e^{5/8}]$ by convexity and $e<2e^{5/8}-1$.  For three or more,
$e^{2t}-1=(e^t-1)(e^t+1)$ and $e^t<15/8$.  For example
$e<2.72$ and $1.86<e^{5/8}<15/8$ follow by summing the exponential
series through degree eight, with tail at most
$x^9/(9!(1-x/10))$ for $0\le x\le1$.

\subsubsection*{Two trace inequalities}
For a Hermitian matrix $\Lambda$ write
$h_Q=\tr(Qe^{\Lambda})/\tr e^{\Lambda}$.  For an effect $Q$ this lies in $[0,1]$,
as seen in an eigenbasis of $\Lambda$.  We claim
\[
 \begin{aligned}
 \tr e^{\Lambda-tQ}&\le(1-(1-e^{-t})h_Q)\tr e^{\Lambda},\\
 \tr e^{\Lambda-tQ}&\ge e^{-th_Q}\tr e^{\Lambda} .
 \end{aligned}
\]
No commutation is needed.  For the upper bound put $A=\Lambda-zQ$ and
$f(z)=\tr e^A$.  The series derivative is
\[
 \frac{d}{dz}e^A=-\int_0^1 e^{(1-s)A}Qe^{sA}\,ds .
\]
Indeed the coefficient of $A^iQA^j$ on the right is
$-1/(i+j+1)!$ by integration of $(1-s)^is^j/(i!j!)$,
and the series converge absolutely on bounded intervals.
Cyclicity gives $f'=-\tr(Qe^A)$.  In an eigenbasis of $A$ with
eigenvalues $a_i$, differentiating once more gives
\[
 \begin{aligned}
 f''(z)
 &=\sum_{i,j}\abs{Q_{ij}}^2\int_0^1 e^{(1-s)a_i+sa_j}\,ds\\
 &\le\sum_{i,j}\abs{Q_{ij}}^2(e^{a_i}+e^{a_j})/2
   =\tr(Q^2e^A)\le-f'(z).
 \end{aligned}
\]
Here we used scalar convexity, Hermiticity and $Q^2\preceq Q$.
Integrating $(e^zf'(z))'\le0$ gives the upper bound.  For the lower
one, let $\lambda_i$ be the eigenvalues of $\Lambda$. In an eigenbasis,
scalar Jensen applied to the spectral measure of $\Lambda-tQ$ at each
basis vector gives $\tr e^{\Lambda-tQ}\ge\sum_i e^{\lambda_i-tQ_{ii}}$.
A second application uses weights $e^{\lambda_i}/\tr e^{\Lambda}$.

\subsubsection*{One slot and a fixed set}
Let a single draw determine both $Q$ and its hit count $v$, and
put $\mu=\E Q$.  Multiply the upper trace bound by the affine
majorant for $e^{tw(v)}$ and discard the nonpositive cross term.
With $a_t=1-e^{-t}$ and $x=h_\mu-e^t\E v\le1$ this gives
\[
 \E\bigl[e^{tw(v)}\tr e^{\Lambda-tQ}\bigr]\le(1-a_t x)\tr e^{\Lambda}.
\]
For $0\le x\le1$ the function $z\mapsto\log(1-x+xe^{-z})$
starts at zero with slope $-x$ and has second derivative
$p(1-p)\le1/4$, where $p=xe^{-z}/(1-x+xe^{-z})$.  Hence
$\log(1-a_t x)\le-tx+t^2/8$.  For $x<0$ use
$\log(1-a_t x)\le-a_t x\le-tx$.  The lower trace bound for
$\mu$ now yields
\[
 \E\bigl[e^{tw(v)}\tr e^{\Lambda-tQ}\bigr]
 \le \exp(t^2/8+te^t\E v)\tr e^{\Lambda-t\mu}.
\]
In particular no independence of the hits and the matrix, or among
hits within a slot, has been used.

For fixed $S$ we integrate out the raw slots in order.  At slot $j$
we condition on the draws for $i>j$, fixing their capped factors
$e^{tw(v_i(S))}$.  Earlier slots already contribute their means
inside the trace, so the Hermitian base is
\[
 \Lambda=-t\sum_{i<j}\mu_i-t\sum_{i>j}Q_i .
\]
Independence of the raw draws leaves the law of slot $j$ unchanged.
The one-slot bound thus accounts for its capped factor and replaces
$Q_j$ by $\mu_j$ in the same exponential.  The raw load bound gives
$\sum_j\E v_j(S)\le(R+1)T\abs{S}$.  Thus
\[
 \begin{aligned}
 \E\left[e^{t\sum_j w(v_j(S))}\tr e^{-tZ}\right]
 &\le e^{Nt^2/8+te^t(R+1)T\abs{S}}\tr e^{-t\sum_j\mu_j}\\
 &\le 2^{n'}e^{Nt^2/8+te^t(R+1)T\abs{S}-tNc}.
 \end{aligned}
\]
The last step bounds each eigenvalue using the whole-placement
comparison.

\subsubsection*{The full-space event}
If $H_{\mathrm c}\not\succeq(c-\beta)\id$, some unit vector gives
$Z$ expectation below $N(c-\beta)+F$.  The least eigenvalue of $Z$
is at most that expectation, so
$e^{tN(c-\beta)+tF}\tr e^{-tZ}>1$.
Thus the failure indicator is bounded by that positive expression
on every tape.  Bound $e^{tF}$ by the sum of the exponentials from
the maximum over $S$.  Taking expectations gives a failure
probability of at most
\[
 2^{n'}e^{N(-t\beta+t^2/8)}
 \sum_{S\subseteq\mathcal V}
     \exp\bigl(-t[\alpha\Delta-e^t(R+1)T]\abs{S}\bigr).
\]

For clarity, $R\ge123$: in the pair case $W\ge206$ and
$129^{618}>122\cdot128^{618}$, while otherwise $W\ge7$.
Also $\gamma^2T\ge49$ since $k\ge2$.  The cap gives
$\alpha\Delta/(RT)\ge48/25$ in either case.  As
$(15/8)(124/123)<48/25-1/50$, the coefficient of $\abs{S}$
in the negative exponent is at least $tRT/50>6$.
Now $\abs{\mathcal V}\le n'$, and
$\log 2+\log(1+e^{-6})<7/10$ by $e^{0.695}>2$ and $e^6>200$
(from the positive series).  The binomial sum therefore gives
\[
 \begin{aligned}
 \Pr[H_{\mathrm c}\not\succeq b_1\id]
 &\le [2(1+e^{-6})]^{n'}\exp(-25N\gamma^2/512)\\
 &\le \exp\bigl((7/10)krm-(1+7k/10)rm\bigr)=e^{-rm},
 \end{aligned}
\]
using $N=rTm$ and the specified ceiling for $T$.  This is one event
on the entire joint space.  No independence after repair is asserted.

\subsection{Local signs and output size}
In the direct case let $H_{\mathrm c}=H$; the rounding estimate
alone gives both implications.  On either branch put idle qubits last
on the realized tape, so $H_{\mathrm c}=H_{\mathrm{act}}\otimes\id_{\mathrm{idle}}$.
Tracing them out preserves every expectation; appending a fixed idle
state extends every trial.  Dropping them and renumbering thus preserves
the minimum, the all-state bound and every slot.

As in the realification of Cubitt, Montanaro and Piddock
\cite[Lemma~22]{cmp}, add one sign qubit per remaining data qubit.
We charge disagreement within each check rather than adding penalty
terms, preserving degrees and the denominator.  For the Pauli matrix
$Y$ put $P_\pm=(\id\pm Y)/2$ and
$P_{\pm,S}=\bigotimes_{i\in S}P_\pm$.  Replace each effect $h$ on its
nonempty support $S$ by the single check
\[
 h\otimes P_{+,S}+\overline h\otimes P_{-,S}
 +\id\otimes(\id-P_{+,S}-P_{-,S}).
\]
The three sign projections resolve the identity, so this is a positive
contraction.  Entrywise conjugation swaps the first two summands and
fixes the last, so the entries are real rational.  For fixed $q,d,\gamma$
the rounded alphabet is finite and arity determines the signs, so the
new alphabet is finite too.  Denote the new mean by $H_1$.

The all-positive sign sector realizes $H_{\mathrm{act}}$.  Conversely, the
checks are block diagonal in the joint sign labels.  In any sector, let
$\sigma_+,\sigma_-$ be the marginals of a data state on the positive and
negative sites.  On the original data use $\sigma_+\otimes\overline{\sigma_-}$.
This reproduces the cost of every constant-sign check: on the negative
side conjugating the state instead of the check preserves the real
expectation.  Each mixed-sign check costs one in the sector and at most
one on this product.  Every sector therefore has minimum at least
$e(H_{\mathrm{act}})$, and coherences between sectors contribute nothing.
Thus $e(H_1)=e(H_{\mathrm c})$.  The conjugated marginal serves only as a
comparison state.

Each sign qubit has the degree of its data qubit, at most $\Delta$.
Every slot remains nonempty and uses at most $2k$ qubits, and no
unused sites remain.  Counting incidences and using the pre-sign
bound ($km$ in the direct case) gives
\[
 m_1=\begin{cases}
 m&\text{direct},\\
 rTm&\text{otherwise},
 \end{cases}
 \qquad
 m_1/\Delta\le n_1\le2km_1,\qquad n_1\le2krm .
\]
With $a_1=a+25\eta$ and $b_1=b-11\eta$ we have
$0<a_1<b_1<1$ and $b_1-a_1\ge28\eta$.  The comparison of minima
proves
\[
 \begin{aligned}
 e_{\mathrm{in}}\le a&\implies e(H_1)\le a_1
                              \quad\text{on every tape},\\
 e_{\mathrm{in}}\ge b&\implies
        \Pr[H_1\succeq b_1\id]\ge1-\exp(-rm).
 \end{aligned}
\]

\subsection{Effective choices}
For fixed $q,d$ all data needed before the draw come from the
explicit input and the binary parameters $r,\gamma$.  Validity
requires no promise test: check the encoding, declared bounds,
cuts and Hermiticity, then the two effect inequalities by rational
principal minors of bounded order.  A malformed body needs no
random bits.  On valid inputs the counter can compute the exact
tape length before any bits are read.  Neither it nor the sampler needs a
ground state, a measurement history or a test of success.

To see the uniform time bound, put $J=\ceil{1/\gamma}$.
The integers $W,T$ are $O(J)$ and $O(J^2)$ respectively, with
constants depending only on $q,d$.  Compute $R$ by rational powers
and a ceiling, and keep both $R$ and $\Delta$ in binary; their bit
lengths are $O(J)$.  No loop of length $R$ or $\Delta$ is needed.
To compute $l_i$, count the powers $b_*^j\le d_i$ for
$1\le j\le30(d_i+1)$.  This range suffices since $b_*^{30}>2$
in both cases.  Even the failed comparisons use only $O(m)$ bits
for these powers.  Sorting the supports, counting codegrees and
evaluating the rational scores for all $W$ shifts use polynomially
many operations on numbers of polynomial bit length: the levels
are $O(\log(2m))$, and even products of the denominators of the
polynomially many summands have polynomial bit length.  The same
reasoning applies to the unary averages.  Grid rounding, decoding,
signing and the two cuts use exact rational arithmetic.

Finally there are at most $rqm$ copied blocks.  The $rTm$ slots,
their tape and both repair scans can be processed
by direct enumeration of slots and available indices.  Compaction
and printing require only the realized incidences and local tables.
This is polynomial time in the input length, $r$, $J$ and the bit
length of $\gamma$, uniformly in both parameters.\qed

\section{Proof of Proposition~\ref{prop:weighted}: weighted interactions}
\label{app:weighted}

Use the notation of Proposition~\ref{prop:weighted}.  We work with
the unnormalized sum $G$ of the $m_1$ checks.
Every step targets the \emph{whole} preceding sum, including its
scalar part.  Thus an error of $m_1/D_{\rm acc}$ in a minimum
costs one share of the budget, with no later multiplication of that
error.  We give the scales for any positive integer $D_{\rm acc}$
and fix it at the end.  There are three steps after the word
reductions that cost a share: routing on restricted paths, lifting
the paths to qubits, and separating the axes.

\subsection{Local rotations and an estimate for arbitrary states}
\label{proof:rotation}

Consider one step with current sum $G_{\mathrm{old}}$.  Call all
qubits already present the data.  Add disjoint blocks with penalties
$D_i\ge0$, each with a unique zero-energy state, called its vacuum,
and gap at least $\lambda>0$.  Write $Q_i$ for the vacuum projection
of block $i$ and set
\[
 D=\sum_i D_i,\qquad P=\prod_i Q_i,\qquad R=(D+P)^{-1}-P .
\]
Thus $P$ leaves the data free, and $R$ inverts $D$ on the complement
of $P$ and vanishes on $P$.  In this subsection $R$ denotes this
inverse, not a Pauli axis.  Identify compressions to $P$ with operators
on the data.

Let $V=\sum_j V_j$ with each $V_j$ centered in the joint vacuum of
the blocks it meets: $P_jV_jP_j=0$, where $P_j$ is the product of
their $Q_i$.  Let $U,W$ act on the data alone.  Suppose that
$D,V,U,W$ together consist of at most $Km_1$ Hermitian pieces
(count each $D_i$ once), with norm, support size and incidence
at most $K$ each.  A data qubit or an entire block counts as one
site.  Take positive integers $K,\Gamma$ with $\lambda\ge1/\Gamma$.
For $r=2$ or $3$ the new sum is $t^r F(1/t)$, where
\[
 F(z)=D+zV+z^2U+z^3W .
\]
The two rules for choosing its coefficients are
\[
 \begin{array}{c@{\qquad}l@{\qquad}l}
 r=2 & W=0 & G_{\mathrm{old}}=U-PVRVP,\\
 r=3 & U=PVRVP & G_{\mathrm{old}}=W+PVRVRVP .
 \end{array}
\]
For use throughout the construction put
\[
 \begin{aligned}
 R_*&=K(1+K^2)^4, & A_*&=K(1+4R_*\Gamma K^2)^4,\\
 C_1&=(K+4\Gamma K^3)K\Gamma, &
 C_*&=KA_*+72A_*^2KR_*\Gamma .
 \end{aligned}
\]
We claim that the choice
\[
 t=\operatorname{rot}(K,\Gamma):=2+2C_1+C_*D_{\rm acc}
\]
costs at most one share under either rule.

\emph{Vacuum coefficients.}
Let $D[j]$ be the sum of penalties on the blocks met by $V_j$, and
let $R_j$ be its reduced inverse, with kernel projection $P_j$.
The skew-adjoint operators
\[
 S_j=R_jV_jP_j-P_jV_jR_j
\]
have norm at most $2\Gamma K$ and the same support bound as $V_j$.
Use a single exponential, with no ordering or commutation hypothesis:
\[
 S=\sum_j S_j,\qquad
 \mathcal L(z)=\exp(-zS)=I+zA+z^2B+\cdots .
\]
On a vacuum input the untouched blocks stay in their vacua, so
$R_jV_jP=RV_jP$.  Consequently
\[
 AP=-RVP,\qquad PAP=0,\qquad (DA+V)P=0 .
\]
In $P\mathcal L(z)^*F(z)\mathcal L(z)P$ the constant and linear coefficients vanish.
At degree two, the terms with $B$ vanish since $DP=0$, and
\[
 P(A^*DA+A^*V+VA)P=-PVRVP .
\]
At degree three the terms with $B$ compress to zero by
$B^*(DA+V)P=0$ and its adjoint.  The cubic coefficient of $\mathcal L$
occurs next to $D$ and drops out as well.  Since $U$ preserves the
vacuum, $A^*U+UA$ has zero compression.  The two coefficients of
degrees two and three are therefore
\[
 U-PVRVP,\qquad W+PA^*VAP=W+PVRVRVP .
\]
In particular, through degree $r$ the compression is just
$z^rG_{\mathrm{old}}$ under the corresponding rule.

\emph{Finite adjoint expansion.}
Join sites in a common drive support, that is, a support of some
$V_j$.  Enlarging a set by all drive supports meeting it multiplies
its size by at most $1+K^2$.  The four-step neighborhood of a piece
has size at most $R_*$.  Conversely a given site is in at most
$R_*$ such neighborhoods: grow from that site for four steps
and count at most $K$ original pieces per reached site.

For a piece $z^a C$, the derivatives at zero of
$\mathcal L(z)^*C\mathcal L(z)$ are
$\operatorname{ad}_S^j C$, with $\operatorname{ad}_S C=[S,C]$.
Through $j=4$ these are supported in the neighborhood above and
have norm at most $A_*$.  Indeed, each commutator uses only the
at most $R_*K$ generators meeting the current support, with norm
factor at most $2(2\Gamma K)$ each.  At real $z$ the derivatives
are unitary conjugates of the same operators.  Thus for $a\le r$
the integral Taylor remainder after scaling by $t^r$ at $z=1/t$
costs at most
\[
 \frac{\norm{\operatorname{ad}_S^{r+1-a}C}}{(r+1-a)!\,t}
 \le A_*/t .
\]
For $a>r$ use unitarity directly.  The total remainder has norm
at most $KA_*m_1/t$.  This gives the upper estimate by appending
vacua to an old ground state and applying $\mathcal L(1/t)$.

\emph{Cost away from the vacuum.}
Take an arbitrary state in the conjugated coordinates and put
$x=\langle D\rangle$.  For a set $\mathcal B$ of blocks let $y_{\mathcal B}$ be the
probability of an excitation in $\mathcal B$.  Since the $Q_i$ commute,
\[
 y_{\mathcal B}=\left\langle I-\prod_{i\in \mathcal B}Q_i\right\rangle
 \le\sum_{i\in \mathcal B}\langle I-Q_i\rangle
 \le\lambda^{-1}\sum_{i\in \mathcal B}\langle D_i\rangle .
\]
The degree-one terms are $V_j+[S_j,D]$.  Each annihilates $P_j$
on both sides: $D[j]S_jP_j=(I-P_j)V_jP_j=V_jP_j$, and the other
penalties commute with $S_j$.  Since $\norm{D[j]}\le K^2$,
their individual norms are at most $K+4\Gamma K^3$.  Multiplying
by the respective excitation probabilities and using incidence
at most $K$ bounds the sum of absolute expectations by $C_1x$.

At degrees two through $r$, we subtract from each local coefficient
its vacuum compression extended by identity on the blocks.  For a
difference $E$ on block set $\mathcal B$ we have $QEQ=0$ with
$Q=\prod_{i\in\mathcal B}Q_i$.  Splitting at $Q$ and applying Cauchy--Schwarz
to the two cross terms gives, for $\norm{E}\le H'$,
\begin{equation}\label{eq:weighted-projection}
 \abs{\langle E\rangle}
 \le H'\bigl(y_{\mathcal B}+2\sqrt{y_{\mathcal B}(1-y_{\mathcal B})}\bigr)
 \le 3H'\sqrt{y_{\mathcal B}}.
\end{equation}
This applies to mixed states by purification.  Here $H'=2A_*$
suffices by contractivity of compression.  At each degree there
are at most $Km_1$ differences, and their excitation probabilities
sum to at most $R_*\Gamma x$ by reverse incidence.  Hence by
Cauchy--Schwarz the retained degrees together cost at most
$C_2\sqrt{m_1x}$ before scaling, where $C_2=12A_*\sqrt{KR_*\Gamma}$.

The extended compressions sum, after scaling, to the old operator
on the data.  Apart from the remainder the extra energy is at least
\[
 \begin{aligned}
 t^r x-C_1t^{r-1}x-C_2t^{r-2}\sqrt{m_1x}
 &\ge \tfrac12 t^r x-C_2t^{r-2}\sqrt{m_1x}\\
 &\ge -\tfrac12 C_2^2m_1 t^{r-4}.
 \end{aligned}
\]
Since $r\le3$, the total loss is at most $C_*m_1/t\le
m_1/D_{\rm acc}$.  The comparison holds for every state in the
conjugated coordinates, with the old energy evaluated on its data
marginal.

\subsection{From Pauli words to pairs and fields}

\emph{The signed vocabulary.}
For a check $h$ of arity $a$ take the $4^{2k}$ tags in base four
(least significant digit first, letters $I,X,Y,Z$).  A tag padded
by identities beyond $a$ has coefficient $2^{-a}\tr(P h)$ for its
prefix word $P$ in the declared order; give all other tags zero.
The coefficients are real rationals of modulus at most one by
Hermiticity, rational entries and $\norm{h}\le1$.  Odd $Y$ parity
gives zero by transposition.  Replace the \emph{word} in every
zero slot by the identity so it never calls for a mediator.  By
Pauli orthogonality the placed sum is exactly $G$.

There is a further restriction.  A signed table on $2r$ positions
has $r\le k$ data positions followed by $r$ signs.  The sign factors
are linear combinations of products of $(I\pm Y)/2$, also in the
mixed sectors.  Trace against $X$ or $Z$ on any such position
vanishes.  Thus in the last $k$ positions of the padded tag only
$I,Y$ can occur with nonzero coefficient: each is a sign or padding.
This argument uses table membership, not a condition on the order of
the physical labels.  It includes the empty prefix.

\emph{Simultaneous replacements.}
Order sites increasingly within each word.  In each pass append a private
mediator $s$ per selected word in list order, treating each $V_s$ as one
centered piece.  Unselected terms enter $U$ at order two or $W$ at order
three.  In a compressed product of two or three insertions of $V$, a
mediator used once gives zero: its vacuum projection commutes with the
reduced inverse and all other insertions.  Thus the responses add.

\emph{Removing $Y$ in pairs.}
The second-order gadget of \cite[Lemma~40]{cmp} removes all $Y$'s in
a word at once.  We remove one pair per word per pass, tracking
incidence and charging one error share per pass.
For a word $cY_iY_jQ$, take the first two $Y$ positions $i,j$ and put
\[
 A=X_iX_jQ,\qquad B=Z_iZ_j,\qquad
 D_s=\ket{1}\bra{1}_s,\qquad V_s=(A+(c/2)B)X_s .
\]
The commuting involutions $A,B$ satisfy $AB=-Y_iY_jQ$.  The flip
creates an excitation of energy one, so the negative quadratic
response is
\[
 -(A+(c/2)B)^2=-(1+c^2/4)I+cY_iY_jQ .
\]
Add $(1+c^2/4)I$ to $U$.  In the new sum the two terms in $V_s$
are separate words, each with at least two fewer $Y$ letters than
the selected word and with weight increased by at most one.  Thus
$k$ passes suffice from width $2k$, with final width at most $3k$.

\emph{Shortening long words.}
For weight $j\ge4$ write the word as $cAB$ on consecutive parts of sizes
$\floor{j/2}$ and $\ceil{j/2}$.  Use the same penalty and
$V_s=(A-(c/2)B)X_s$.  Now the negative response is
$-(1+c^2/4)I+cAB$, with the same scalar compensation.  The new
weight is at most $\ceil{j/2}+1<j$.  After at most
$3k-3$ passes every word has weight at most three.

\emph{Three distinct sites.}
For $cABC$ with single letters on three different qubits take
\[
 D_s=\ket{1}\bra{1}_s,\qquad
 V_s=(A+B)X_s+(c/2)C D_s .
\]
At second order the flip must occur twice, giving $(A+B)^2$.
At third order the outer insertions must flip and the middle one
must preserve the excitation.  Both inverse denominators are one,
so the cubic term is
\[
 (c/2)(A+B)C(A+B)=cC+cABC .
\]
Use the third-order rule, adding $(A+B)^2$ to $U$ and $-cC$ to
$W$.  On expanding $D_s=(I-Z_s)/2$, the new sum contains only
pairs, single-site fields and scalars.

\emph{Mixed axes.}
For $cX_iZ_j$ choose
\[
 \begin{aligned}
 D_s&=\tfrac12\bigl(I-(X_s+Z_s)/\sqrt2\bigr),\\
 V_s&=X_i(X_s-I/\sqrt2)+cZ_j(Z_s-I/\sqrt2).
 \end{aligned}
\]
The gap is one.  In the real vacuum of $D_s$ both letters have
mean $1/\sqrt2$ and variance $1/2$.  The means of $X_sZ_s$ and
$Z_sX_s$ vanish by real skew-symmetry, so either ordered product
of the centered letters has mean $-1/2$.  The negative quadratic
response is therefore
\[
 -\tfrac12(1+c^2)I+cX_iZ_j .
\]
Add $(1+c^2)I/2$ to $U$.

\emph{Pass sizes and scales.}
In each replacement expand $t^rF(1/t)$ without merging terms.
More explicitly, the following lists give the word order, with
coefficients as above after scaling; write $A=X_i,B=Z_j$ in the
last row.  Separate the two contributions to $C$ in the triple
row, first from $V_s$, last from $W$.
\[
 \begin{array}{c|l}
 Y\text{ removal or split}& I,Z_s,AX_s,BX_s,I\\
 \text{triple}& I,Z_s,AX_s,BX_s,C,CZ_s,I,AB,C\\
 \text{mixed}& I,X_s,Z_s,AX_s,A,BZ_s,B,I
 \end{array}
\]
An unselected word is copied once.  Pad every row to nine slots
with zero multiples of $I$.  The pass plan and successive input
width bounds $a$ are
\[
 \begin{array}{c|cccc}
 &Y\text{ removal}&\text{split}&\text{triple}&\text{mixed}\\ \hline
 a&2k,\ldots,3k-1&3k,3k-1,\ldots,4&3&2 .
 \end{array}
\]
Its length is $r_{\rm w}=4k-1$.  Start with
$K=(2k+\Delta+1)4^{2k}$ and for each pass use
\[
 \begin{aligned}
 K'&=4K+a+20(1+K+K^2)+2,\qquad t=\operatorname{rot}(K',1),\\
 K_{\rm next}&=9(K+1)+4(1+t)^3(1+K)^2 .
 \end{aligned}
\]
Indeed $K$ bounds the numbers of sites and words per $m_1$, the
incidence per site and each absolute coefficient.  This holds
initially by the degree bound and $n_1\le2km_1$.  Before expansion
each word contributes at most four pieces (one each in $D,V,U,W$)
on at most $a+1$ sites, each of norm at most $10(1+K+K^2)$
by the formulas.  Thus $K'$ suffices for the rotation.  Each of
the nine children has coefficient bounded by $4(1+t)^3(1+K)^2$,
and uses only parent sites and possibly its private mediator.
This proves the induction with $K_{\rm next}$.  Denote the terminal
bound by $K_\infty$.

Only $XX,ZZ$ pairs, $X,Z$ fields and scalars remain.  Retain
nonzero pairs separately in list order with increasing endpoints.
Combine fields by site and axis before testing for zero.  These
tests are exact in $\mathbb Q(\sqrt2)$ using rational coordinates.
Keep a scalar slot for every terminal address, zero for nonscalars;
their number is $s_{\rm sc}=4^{2k}9^{r_{\rm w}}m_1\le K_\infty m_1$.
Individual pairs and scalars have magnitude at most $K_\infty$,
combined fields at most $K_\infty^2$.  The minimum has changed by
at most $r_{\rm w}m_1/D_{\rm acc}$.

\emph{A sharper count.}
Let $n$ count all sites so far, $p$ the retained pair occurrences
and $f$ the site-axis labels occupied by at least one pair end.
Thus $f\le2\min(n,p)$; a surviving field alone does not count.
To bound $(n-n_1,p)$, charge each initial nonzero word of weight
$w$ with $2y$ letters $Y$ and $z$ letters $Z$ as follows.
Put $j=w+y$.  For $j<2$ charge nothing; for $j=2$ charge
$(0,1)$ for like axes or $(1,2)$ for unlike axes.  For $j\ge3$
put $\tau=y+j-2$ and $e=y+\min(z,j-2)$.  Charge
\[
 (\tau-1+2\tau+2e,\ 5\tau+2e).
\]
Indeed removing the $Y$'s costs $y$ mediators, producing $y$
extra $ZZX$ triples and a word of length $j$.  Its splits cost
$j-3$ mediators and leave $j-2$ triples: both children have
length at least three and the sum of their lengths is $j+2$.
The splits partition the old $Z$'s, so at most $e$ of the $\tau$
triples are not all $X$.

Each triple costs one mediator and gives four pairs.  If its
successive $Z$ indicators are $z_1,z_2,z_3$, the number of mixed
corrections is
\[
 z_1+z_2+(1-z_3)+|z_1-z_2|.
\]
It is one for $XXX$ but can be three, as for $ZZX$; the last
letter is not freely reordered.  Each correction adds one site
and one net pair.  This proves the charge, including the
$\tau-1$ mediators before the triple pass.

Sum over even-$Y$ tags in $\{I,X,Y,Z\}^k\times\{I,Y\}^k$.
For $k=2$ the totals by $(w,y)$ are
\[
 \begin{array}{c|rrrrrr|r}
 (w,y)&w\le1&(2,0)&(2,1)&(3,1)&(4,1)&(4,2)&\text{total}\\ \hline
 \text{tags}&5&4&6&12&4&1&32\\
 \text{new sites}&0&2&42&132&60&21&257\\
 \text{pairs}&0&6&72&216&96&34&424
 \end{array}
\]
For example, the multiplicities by $w,2y,z$ are the coefficients
of $x^w u^{2y}v^z$ in
$(1+x+xu+xv)^k(1+xu)^k$.  Thus $n\le n_1+257m_1$ and
$p\le424m_1$ at $k=2$.  In general $w\le2k$, $y,z\le k$
give at most $(16k,24k)$ per tag, with at most $8^k$ tags.
In particular
\[
 \ell_0:=n+4p+f\le3n+4p\le Lm_1,\qquad
 L=\begin{cases}2493&k=2,\\160k\,8^k&k>2.\end{cases}
\]
Here $3(4+257)+4\cdot424=2479\le2493$; we use the stated
slack in the common scales.

\subsection{Restricted paths and the choice of ports}

Scan occupied labels by axis ($X$ then $Z$), then by site within
an axis.  For each label $i$ of degree $d_i$ introduce one path
block.  Its $\ell=2d_i+1$ positions, numbered $0$ through
$\ell-1$, will become qubits.  Position zero is reserved for the
data link.  Each positive position can serve at most one pair end.
We first calculate responses \emph{on the path}, before introducing
a wall penalty.

\emph{Sine modes.}
On vertices $0,\ldots,\ell$ write $E_j$ for the symmetric adjacency
of the single edge $(j,j+1)$.  For $N=\ell+2$, $\theta=\pi/N$
and $1\le h<N$ put
\[
 D_i=2\cos\theta\,I-\sum_{j=0}^{\ell-1} E_j,\qquad
 v_h(j)=\sqrt{2/N}\sin((j+1)h\theta) .
\]
The sine recurrence with zeros at the two exterior vertices gives
eigenvalues $2(\cos\theta-\cos(h\theta))$.  They are distinct;
summing the squared sines by the geometric series gives $N/2$,
so the columns are orthonormal.  The norm is at most four, the
vacuum is $a=v_1$, and the gap is
$4\sin(3\theta/2)\sin(\theta/2)\ge12/N^2$ by the chord bound.
Let $R_i$ be the reduced inverse.  Set $u=R_i E_0a$ and
\[
 \chi_j=\langle a,E_0 R_i E_j a\rangle,\qquad
 w_j=a_ja_{j+1},\qquad r_j=u_j/a_j .
\]
Every $a_j\ge(2/N)\sqrt{2/N}$, hence $w_j\ge8/N^3$.

\emph{Flux estimate.}
We have $u\perp a$ and $D_i u=E_0a-2w_0a$.
For $1\le j<\ell$, multiply the equation at vertex $j+1$
by $a_{j+1}$ and subtract the vacuum equation there times $u_{j+1}$.
The flux $F_j=u_ja_{j+1}-u_{j+1}a_j$ satisfies
\[
 F_j-F_{j+1}=2w_0a_{j+1}^2,\qquad F_\ell=0.
\]
Thus $F_j=2w_0\sum_{b>j}a_b^2$.  Since the vacuum equation
gives $a_j\le2a_{j+1}$,
\[
 r_j-r_{j+1}=F_j/w_j\ge w_0,\qquad
 \chi_j/w_j=r_j+r_{j+1}.
\]
The normalized responses at successive positive positions drop
by at least $w_0\ge8/N^3$.  A response of magnitude below $N^{-6}$
has normalized magnitude below $1/(8N^3)$, so there is at most
one such position.

For $\ell=3$ we must rule out even one exceptional position.
Write $a=(x,y,y,x)$, $w=xy$.  The first two vacuum rows give
$y^2-x^2=w$ and normalization gives $x^2+y^2=1/2$,
so $w^2=1/20$.  The first row of the inhomogeneous equation and
the two tail fluxes give
\[
 yu_0-xu_1=w(1-2x^2),\qquad y(u_1-u_2)=w,\qquad
 xu_2-yu_3=2wx^2 .
\]
Subtract the last from the first to obtain
$y(u_0+u_3)-x(u_1+u_2)=2w^2$.  Together with $u\perp a$
this gives $u_1+u_2=-x/5$.  Substitution yields
\[
 \chi_1=-w/5,\qquad \chi_2=-1/4+w/10 ,
\]
both of magnitude at least $5^{-6}$.

\emph{Rational screen.}
Use rational estimates $\widehat\chi_j$ to accuracy $1/(8N^6)$.
In detail, for $s_{hj}=\sin((j+1)h\theta)$ set
$B_{jh}=s_{1j}s_{h,j+1}+s_{1,j+1}s_{hj}$.  Use the spectral sum
\[
 \chi_j=\frac4{N^2}\sum_{h=2}^{N-1}
       \frac{B_{0h}B_{jh}}{2(\cos\theta-\cos(h\theta))}
\]
with each sine and cosine replaced to precision $12+9N$ bits
of absolute accuracy.  Specifically, at $p'=12+9N$, reduce the
angle numerators modulo $2N$, use $p'+5$ terms at each argument
in $\pi/4=\arctan(1/2)+\arctan(1/3)$ and $p'+15$ terms of
the respective sine or cosine series.  The angle and Taylor errors
sum to at most $3\cdot2^{-p'-2}$: use the alternating series bound
and, for arguments of magnitude at most ten, $26!>10^{26}$ with
successive factorial-tail ratios below $1/2$ thereafter.  Thus
the entry error is at most
$\epsilon=1/(4096N^9)$.  Each $B$ has magnitude at most two and
error at most $6\epsilon$, so numerator and denominator errors are
at most $60\epsilon$ and $4\epsilon$.  Both denominators are at
least $1/N^2$; subtracting fractions bounds the quotient error by
$128\epsilon N^4$.  Summing and multiplying by $4/N^2$ gives the
claimed accuracy.  Accept a positive port if
\[
 |\widehat\chi_j|\ge3/(4N^6).
\]
Every $|\chi_j|\ge N^{-6}$ passes, and every accepted port has
$|\chi_j|\ge5/(8N^6)$.  Either sign is allowed.

\emph{Balanced orientation by splicing.}
View the pair occurrences as edges on the occupied labels.  While
two distinct active edges have a common end, take the first such
choice in lexicographic order of the two edge indices and the two
end bits (first end before second).  Splice them there: delete
the first edge and at the second index put the edge from the other
end of the first to the other end of the second, allowing loops.
Orient the remaining edges as listed, then undo the splices in
reverse order, directing both constituent edges along the joined
edge, using its end bits even for loops.  Just before undoing the
splices each label meets at most one edge.  Undoing a splice restores
one incoming and one outgoing incidence at the joined label and
preserves all other end contributions.  Thus the two counts differ
by at most one.

This orientation orders the ends of each original pair without
changing the list order.  At label $i$, outgoing ends in list order
take the accepted even ports in increasing order.  Incoming ends in
list order take the accepted odd ports in increasing order.  Each
direction needs at most $\ceil{d_i/2}$ slots.  For $d_i\ge2$ this
is at most $d_i-1$, and each parity has $d_i$ positive positions
before screening; for $d_i=1$ both pass.  The data have color zero.
Colors alternate along each chain, starting with color one at position
zero.  Every link and every bridge then joins unlike colors.

\subsection{Reproducing the pair interactions}

Write $g_i$ for the path vacuum at label $i$, and restore the
chain index on $E_{iu}$ and $\chi_{iu}$.  Define
\[
 \mu_{iu}=\bra{g_i}E_{iu}\ket{g_i},\qquad M_{iu}=E_{iu}-\mu_{iu}I .
\]
Let $A_i$ be the data letter belonging to chain $i$.
Write $e=(iu,ju')$ for an old pair of coefficient $c_e$ whose
chosen positions are $u$ on chain $i$ and $u'$ on chain $j$.
Use the third-order rule with
\[
 V=\sum_i A_i M_{i0}
     +\sum_{e=(iu,ju')} b_e M_{iu}M_{ju'},\qquad
 b_e=\frac{c_e}{4\chi_{iu}\chi_{ju'}} .
\]
The gains use the signed responses, not their magnitudes or the
screening estimates.  Call the first type of insertion a single and
the second a bridge.
Each insertion is centered on \emph{each} chain it touches.
Consequently any chain touched just once kills a compressed product:
its vacuum projection passes through all the other insertions and
through the inverse of the block sum.

In $PVRVP$ the only surviving possibilities are two singles on
one chain, giving $A_i^2=I$, or two bridges on the same pair of
chains.  The quadratic term is scalar.  At third order, zero or
one single can produce only scalars or fields.  Three singles must
belong to one chain and give $A_i^3=A_i$.  With two singles and
a bridge, the singles must meet opposite ends of that bridge.
The two data letters then act on distinct qubits.

Fix excited eigenvectors $f_i,f_j$ at those ends, of energies
$x,y>0$ respectively, in real orthonormal eigenbases.  Apart from
$b_e A_iA_j$, all six orders have the same numerator, the product
of the two factors
\[
 \bra{g_i}M_{i0}\ket{f_i}\bra{f_i}M_{iu}\ket{g_i},
 \qquad
 \bra{g_j}M_{j0}\ket{f_j}\bra{f_j}M_{ju'}\ket{g_j}.
\]
Reversing the local order leaves each factor unchanged by reality.
A middle bridge has one excitation on either side of it.  A first
or last bridge has a two-chain excitation on one side of the middle
single.  The six inverse factors therefore sum to
\[
 \frac{2}{xy}+\frac{2}{x+y}\left(\frac1x+\frac1y\right)
 =\frac4{xy}.
\]
Centering does not change vacuum-to-excited matrix elements.  Summing
over $f_i,f_j$ gives the pair coefficient
$4b_e\chi_{iu}\chi_{ju'}=c_e$.  Take $U$ equal to the quadratic
scalar and $W$ equal to the old fields and scalars minus all fields
and scalars from the cubic response.  This reproduces the entire old
sum in the third-order rule.

\emph{Local sums.}
For clarity, let $q(\alpha,\beta)$ and $c(\alpha,\beta,\eta)$
denote the ordered vacuum matrix elements with one and two
intervening $R$'s, respectively, using only the block factors of
the insertions, including their gains $b_e$.  In the product sine
basis $R$ uses the reciprocal of the \emph{sum} of excitation costs,
zero only on the joint vacuum.  In these sums use $i$ for a single
and $e$ for a bridge.  Write $I_i$ for the bridges incident to $i$
and $N_e$ for the union of the incident sets at the ends of $e$.
Define
\[
 q_i=q(i,i),\qquad
 q_e=\sum_{a\in N_e}q(e,a),\qquad
 c_e^{(3)}=\sum_{a,b\in N_e}c(e,a,b),
\]
\[
 c_i^{(3)}=c(i,i,i)+\sum_{a,b\in I_i}
 \bigl(c(i,a,b)+c(a,i,b)+c(a,b,i)\bigr).
\]
Here and below the sums include repeated occurrences and parallel
edges.  A bridge disjoint from the designated first bridge or
single would have to be covered by the other bridge, hence have
the same two ends as that bridge, leaving the designated insertion
uncovered.  This proves the indicated restrictions by the
single-touch test.  In particular, of at most six touches in a
nonzero cubic term, every chain receives at least two; connectedness
alone would not imply the three-chain bound.  With $G_{\rm sf}$
the old sum of scalars and fields, the corrections are exactly
\[
 U=\left(\sum_i q_i+\sum_e q_e\right)I,\qquad
 W=G_{\rm sf}-\sum_e c_e^{(3)}I-\sum_i c_i^{(3)}A_i .
\]
For computation sum the modes reached from the left and
right vacuum entries separately.  Each end varies at most two
indices, and the middle factor imposes equality on every spectator.
There is no scan over all product modes.

\emph{Routing scale.}
For the rest of the proof set $K=K_\infty$, $H=L+K$ and
$P_*=2K+1$.  Every chain has length at most $P_*$ by the
incidence bound.  The following integers bound, respectively,
the inverse gap, gain magnitude, drive norm, and individual
quadratic and cubic matrix elements:
\[
 \begin{aligned}
 \Gamma&=(P_*+2)^2,& b_{\rm gain}&=K(P_*+2)^{12},\\
 V_*&=(1+b_{\rm gain})[2(P_*+1)]^2,&
 q_*&=V_*^2\Gamma,\quad c_*=V_*^3\Gamma^2 .
 \end{aligned}
\]
Indeed $4(5/8)^2>1$ in the gain denominator, a centered flip has
norm at most two, and $\norm{R}\le\Gamma$.  Take
\[
 \begin{aligned}
 C={}&4+K+K^2+b_{\rm gain}+V_*+q_*+2P_*q_*\\
     &+(2P_*)^2 c_*+c_*+3P_*^2c_*,\\
 t={}&\operatorname{rot}(14H+P_*+C+6,\Gamma).
 \end{aligned}
\]
The bound $C$ covers each grouped correction above separately
by $|I_i|\le P_*$ and $|N_e|\le2P_*$, as well as each old field
or scalar and each drive and penalty.  Counting one scalar for
each $q_i,q_e,c_e^{(3)}$ and one field for each $c_i^{(3)}$,
the number of pieces is at most
$4f+3p+s_{\rm sc}+2n\le14Hm_1$.  Support size is at most two.
A data site has at most two singles, two old fields and two
field corrections.  A block meets its penalty, its single and
at most $P_*$ bridges.  Thus the rotation estimate applies and
the sum $t^3D+t^2V+tU+W$ on the restricted paths costs one share.

\subsection{From paths to unrestricted qubits}

For a chain of axis $X$ take the wall cost
\[
 W_{\mathrm c}=\frac{I-Z_0}{2}
   +\sum_{j=1}^{\ell-1}\frac{I-Z_{j-1}Z_j}{2}
   +\frac{I+Z_{\ell-1}}2-I .
\]
This counts changes of bit between a fixed zero on the left and
a fixed one on the right, minus one.  Its kernel has basis
$p_j=\ket{0^j1^{\ell-j}}$, $0\le j\le\ell$.  A flip stays in the
kernel precisely when it moves the change by one position, so
$X_u$ compresses to $E_u$ in this basis.  For axis $Z$ interchange
$X,Z$ by conjugating the whole chain by Hadamards.  Write $P_{iu}$
for the chain-axis letter, $\Pi_i$ for the path projection and
$W_{{\rm c},i}$ for the corresponding cost.  In both cases
$W_{{\rm c},i}\succeq I-\Pi_i$.

Let $X_{\rm free}$ denote the sum $t^3D+t^2V+tU+W$ with each $E_{iu}$
replaced by $P_{iu}$, keeping all offsets and means unchanged.
Use $X_{\rm free}+t^3\Lambda\sum_i W_{{\rm c},i}$ on the full
qubit space, where
\[
 \begin{aligned}
 B_{\rm loc}&=t^3(P_*+2)+4t^2(P_*+1)(1+b_{\rm gain}),\\
 \Lambda&=1+18H B_{\rm loc}^2D_{\rm acc}.
 \end{aligned}
\]
Its compression by the product of path inclusions is exactly the
restricted sum.  In particular the two factors in a bridge compress
separately because the chains are distinct.  This gives the trial
bound.  All inverses in the construction were taken on the restricted
blocks.

\emph{Lower bound by successive resets.}
On chain $i$ the Kraus operators~$L_\alpha$ are
\[
 \Pi_i,\qquad \ket{g_i}\bra{x}(I-\Pi_i),
\]
where $x$ runs over an orthonormal basis of the physical chain
and $g_i$ is the embedded path vacuum.  We have
$\sum_\alpha L_\alpha^*L_\alpha=I$.  The output lies on the path,
and the channel fixes states supported there.  Its unital adjoint
$\mathcal R_i$ fixes operators off this chain.  The part $Y_i$ of
$X_{\rm free}$ incident to the chain
has norm at most $B_{\rm loc}$: the unpenalized block costs at most
$t^3(\ell+2)$ and at most $P_*+1$ drives cost at most
$4t^2(1+b_{\rm gain})$ each.  Both data corrections are spectators.

Thus $\mathcal R_i(X_{\rm free})-X_{\rm free}=\mathcal R_i(Y_i)-Y_i$ has norm
at most $2B_{\rm loc}$ and zero compression to $\Pi_i$.
If $q^2$ is the probability outside this path, the projection
estimate~\eqref{eq:weighted-projection} with $H'=2B_{\rm loc}$ bounds
the increase in expectation by
\[
 6B_{\rm loc}q\le t^3\Lambda q^2+
             \frac{9B_{\rm loc}^2}{t^3\Lambda}.
\]
Starting from any joint state, we reset each chain once.
The other resets preserve the expectation of $W_{{\rm c},i}$,
so $q^2$ at reset $i$ is at most the initial expectation of that
wall cost.  Telescoping compares the final path energy with the
initial penalized energy, up to
$9f B_{\rm loc}^2/(t^3\Lambda)\le m_1/D_{\rm acc}$ since
$f\le2Hm_1$.  In particular no paid penalty enters a later
incident norm.  This proves the unrestricted lower bound, including
the empty collection of paths.

\emph{Physical slots.}
There are $\sum_i(2d_i+1)=4p+f$ chain positions, hence $\ell_0$
sites including data.  Append the chains in label order.  List the
$f$ data links of weight $t^2$, the $p$ bridges of weight $t^2 b_e$
and the $4p$ transverse chain bonds of weight $-t^3\Lambda/2$,
in that order.  By the port allocation they are distinct even for
parallel old pairs.  The coloring above makes the graph bipartite.

Keep a field slot on each data axis, on the chain axis at every
position and on the transverse axis at both ends, \emph{even at
combined zero}.  Again scan $X$ then $Z$, in site order within each
axis.  The data field is the old field (zero if absent)
plus $-t^2\mu_{i0}-c_i^{(3)}$ when its label has a chain.
Each chain-axis field starts at $-t^3$; at a bridge end add
$-t^2 b_e$ times the mean at the \emph{opposite} end.  The first
and last transverse fields are $-t^3\Lambda/2$ and $t^3\Lambda/2$.
Retain the $s_{\rm sc}$ old scalar slots and append one per chain and
one per bridge, respectively:
\[
 \begin{aligned}
 &t^3\bigl((\ell_i-1)\Lambda/2+2\cos\theta_i\bigr)+tq_i,\\
 &t^2 b_e\mu_{iu}\mu_{ju'}+tq_e-c_e^{(3)}
       \qquad(e=(iu,ju')) .
 \end{aligned}
\]
These expressions follow by expanding the centered insertions
and the wall costs.  A common bound for each individual pair,
field or scalar is
\[
 \begin{aligned}
 H_{\rm p}={}&1+2C+t^2+t^2C+tC+t^3+t^3\Lambda\\
             &+2P_*t^2 C+t^3(P_*\Lambda+2),
 \end{aligned}
\]
using $|\mu_{iu}|\le1$ and the separate bounds on the corrections.

At a data qubit each axis has at most one link and one combined
field.  At a chain qubit the chain axis has at most one link or
bridge and one combined field.  The other axis has two bonds at
an interior position, or one bond and an endpoint field.  Thus
there are at most two incidences on each axis at every qubit,
counting fields.
Consequently, with $P_0,F_0$ the numbers of physical pairs and
structural fields,
\[
 P_0=5p+f,\qquad F_0=2n+4p+3f,\qquad 2P_0+F_0\le4\ell_0 .
\]

\subsection{Separating the two axes and eliminating fields}

Set
\[
 N_3=4L,\qquad T_{\rm tr}=1+100N_3H_{\rm p}^2D_{\rm acc},\qquad
 J_0=T_{\rm tr}+2H_{\rm p}.
\]
\emph{Three qubits per site.}
Replace each qubit by a triple $(a,c,b)$, using local site names
here.  Give $a,b$ the old color and $c$ the opposite color.  The
penalty on the triple is
\[
 T_{\rm tr} D_{\mathrm{tr}},\qquad
 D_{\mathrm{tr}}=\sqrt2 I-S,\qquad
 S=Z_aZ_c+X_cX_b .
\]
The two summands of $S$ anticommute, so $S^2=2I$.  Since $S$ is
traceless, the ground space has dimension four and the unscaled
gap is $2\sqrt2$.  The letters
\[
 \bar X=X_aX_cX_b,\qquad \bar Z=Z_aZ_cZ_b
\]
commute with $S$ and anticommute with one another.  Choose a basis
of the positive eigenspace of $\bar Z$ diagonalizing $S$, and use
$\bar X$ to pair it with the negative eigenspace.  In these coordinates
$\bar X,\bar Z$ are the usual letters on a qubit tensored with
identity on a multiplicity space of dimension four.  Restriction
to the ground space reduces the multiplicity dimension to two.

Writing $Q$ for the ground projection, the identities
\[
 X_a S+S X_a=2\bar X,\qquad Z_b S+S Z_b=2\bar Z
\]
and $SQ=\sqrt2 Q$ give
\[
 QX_aQ=Q\bar X Q/\sqrt2,\qquad QZ_bQ=Q\bar Z Q/\sqrt2 .
\]
Route $X$ to $a$ and $Z$ to $b$, multiplying each field by $\sqrt2$
and each pair by $2$.  On the product of the ground spaces the
compression is the old sum on the logical qubits.  Tensoring a
logical ground state with any unit vector in the retained multiplicity
spaces gives a trial state of energy equal to the old minimum.

For the lower bound compare each routed term with the old term
written in full triple letters.  The latter sum has the old minimum
on the \emph{whole} space, since it is identity on the multiplicity
factors.  Each difference has zero compression to the product of
the ground spaces of the triples it meets.  Let $x$ be the expected
sum of the unscaled $D_{\mathrm{tr}}$.  The projection
estimate~\eqref{eq:weighted-projection} does not require rank one.
We bound excitation probabilities using only the commutativity of
the ground projections and the gap $2\sqrt2$.  There are at most
$P_0+F_0\le N_3m_1$ differences, each of norm at most $3H_{\rm p}$
and at most four per triple.  With $H'=3H_{\rm p}$, Cauchy--Schwarz
bounds the sum of the absolute expectations by $C_3\sqrt{m_1x}$, where
\[
 C_3=9H_{\rm p}\sqrt{4N_3/(2\sqrt2)} .
\]
Including the penalties, the extra energy is at least
\[
 T_{\rm tr}x-C_3\sqrt{m_1x}\ge-\frac{C_3^2m_1}{4T_{\rm tr}}
                  \ge-\frac{m_1}{D_{\rm acc}} .
\]
Each outside qubit now has at most two old incidences on its routed
axis and one internal bond on the other axis.  The middle qubit has
one bond of each kind.  This gives degree at most three including
fields, and at most two incidences of either axis.  Routing preserves
simplicity and the specified colors make every pair bichromatic.

\emph{Sign qubits.}
For each physical qubit $v$ of the triples introduce two private
qubits $s(v,R)$, one for each $R=X,Z$, of color opposite to $v$.
Replace a field $hR_v$ by $hR_vR_{s(v,R)}$.  Retain every pair
$wR_vR_z$, including the internal bonds, and add its mirror penalty
\[
 J_0\bigl(I-R_{s(v,R)}R_{s(z,R)}\bigr),
\]
where $J_0$ dominates both the internal strength $T_{\rm tr}$ and every
doubled pair magnitude.  Only one letter acts on each sign qubit,
so we can split the operator into simultaneous sign sectors
$\sigma_{v,R}\in\{1,-1\}$.  The all-positive sector gives back the
sum before this step.

In a fixed sector conjugate each physical qubit $v$ by a Pauli
operator sending $R_v$ to $\sigma_{v,R}R_v$ on both axes.  The
choices $I,Z,X,Y$ flip respectively neither axis, only $X$, only
$Z$, or both.  All fields now agree with the old fields.  An
agreeing pair is unchanged; for a disagreeing pair the change,
including its own mirror penalty, is
\[
 2J_0 I-2wR_vR_z\succeq0 .
\]
This comparison holds separately in every sector, so superpositions
of sign sectors cannot lower the minimum.  The step is exact.
The new graph is simple: the field links use private sign qubits
and the mirror links copy distinct pairs on the corresponding axis.
It remains bipartite since both colors are reversed on a mirror
link.  Each physical qubit keeps its degree counting a field as one
link.  Each sign qubit has at most two incidences \emph{in total}
since its mirrors and field link copy incidences on a single axis.

\emph{Realized counts.}
There are $9\ell_0$ vertices, including unused signs.  List the
internal $ZZ$ bonds, the internal $XX$ bonds and the $P_0$ routed
pairs, followed by their mirrors in the same order and then the
$F_0$ field links.  Hence
\[
 M=2(2\ell_0+P_0)+F_0=6n+30p+9f,\qquad
 4\ell_0\le M\le8\ell_0.
\]
Only outside triple vertices can have degree three, precisely
when the corresponding old axis had two incidences.  These are
the $f$ data axes with links, the $f+2p$ chain axes with links
or bridge ends, and all $4p+f$ transverse axes.  The graph therefore
has $3f+6p$ cubic vertices.  The number of mergers is
$h_{\rm grp}=3f+6p$ in the grouped format (one per cubic vertex)
and $h_{\rm grp}=0$ in the pair format.

Write $G_{\rm raw}$ for the resulting sum including shifts.
Append one scalar $T_{\rm tr}\sqrt2$ per triple and $J_0$ per mirror
to the earlier scalar slots.  The number of scalar and edge
entries together is
\[
 s_{\rm sc}+f+p+\ell_0+(2\ell_0+P_0)+M
 =s_{\rm sc}+9n+48p+14f\le s_{\rm sc}+14\ell_0 .
\]
Each has magnitude at most $C_{\rm raw}=H_{\rm p}+2T_{\rm tr}+J_0$.
This bounds individual terms, not their extensive scalar sum.

\subsection{Rounding the signed sum and normalizing}

Put $\delta=\gamma/16$, $J=\ceil{1/\gamma}$ and use the following
parameters throughout, evaluating the preceding recursions with
the specified $D_{\rm acc}$.  Here $\operatorname{size}(v)$ is the
binary length of a positive integer $v$.
\[
 \begin{aligned}
 D_{\rm acc}&=64(r_{\rm w}+3)J, &
 E&=K_\infty+20L,\qquad U=C_{\rm raw}+2,\\
 p_{\rm mesh}&=10+\operatorname{size}(EJ), &
 \rho&=2^{-p_{\rm mesh}},\\
 B_0&=2^{\operatorname{size}(2U+\Delta(1+EU))}, &
 s_0&=2^{3+\operatorname{size}(EJ)}B_0 .
 \end{aligned}
\]
The symbol $U$ here is a bound on rounded entries, not a rotation
coefficient.  At fixed $k$ the recursions have fixed length and
use only sums, products and fixed powers.  Since
$v<2^{\operatorname{size}(v)}\le2v$, they give polynomial majorants
in $\Delta,J$ also for $B_0,s_0,\rho^{-1}$.  Use binary arithmetic for
these bounds; the port scans use actual degrees, not $\Delta$.

The $r_{\rm w}$ word passes and the three later comparisons give
\[
 \abs{\lambda_{\min}(G_{\rm raw})-\lambda_{\min}(G)}
 \le (r_{\rm w}+3)m_1/D_{\rm acc}\le\delta m_1/4 .
\]
For each scalar and edge entry use a rational approximation
within $\rho/4$, round it to the nearest multiple of $\rho$
(ties toward the smaller value), and replace a zero \emph{edge}
result by $+\rho$.  The change is at most $2\rho$ per entry,
even for a negative weight rounded to zero.  No slot is removed.
The required rational approximations use the sine sums above;
the precision algorithms are given in Appendix~E.

Sum the rounded scalars with their signs to obtain $c$.  With
$R_e$ denoting the Pauli product on edge $e$, write
$J'=cI+\sum_e w_eR_e$ for the rounded sum.
There are at most $Em_1$ entries and
$\rho\le1/(1024EJ)\le\delta/(64E)$.  Hence
\[
 \begin{aligned}
 \norm{J'-G_{\rm raw}}&\le2\rho Em_1\le\delta m_1/32,\\
 \abs{\lambda_{\min}(J')-\lambda_{\min}(G)}
 &\le\delta m_1/2 .
 \end{aligned}
\]
Moreover $|c|\le EUm_1$, $0<|w_e|\le U$.  Put $u_e=w_e/B_0$.
Then $0<|u_e|\le1/2$ and the effects $(I+u_eR_e)/2$ are positive
contractions.  Their actual uniform mean is
\[
 K_{\rm w}=\tfrac12 I+\frac{J'-cI}{2MB_0}.
\]
Thus $\lambda_{\min}(G)\le m_1a_1$ implies
$\lambda_{\min}(K_{\rm w})\le a_2$, and $G\succeq m_1b_1 I$
implies $K_{\rm w}\succeq b_2 I$, where
\[
 a_2=\tfrac12+\frac{m_1(a_1+\delta/2)-c}{2MB_0},\qquad
 b_2=\tfrac12+\frac{m_1(b_1-\delta/2)-c}{2MB_0}.
\]
The adjusted input cuts $a_1+\delta/2$ and $b_1-\delta/2$ lie in
$[0,1]$ since $b_1-a_1\ge7\delta$.  As $m_1\le n_1\Delta$ and
$4n_1\le4\ell_0\le M\le8Lm_1$, the output cuts $a_2$ and $b_2$ each
lie within $\Delta(1+EU)/(8B_0)\le1/8$ of $1/2$.
Consequently $a_2,b_2\in[3/8,5/8]$ and
\[
 b_2-a_2\ge\frac{6\delta m_1}{2MB_0}
 \ge\frac{3\gamma}{128LB_0}=:g .
\]
Finally each $u_e$ is a multiple of the common spacing
\[
 \frac{\rho}{B_0}=\frac1{128s_0}
 \le\frac{\gamma}{1024EB_0}\le\frac g{24},
\]
since $E\ge L$.  In particular $1/g\le128LB_0J/3$.
Both formats use the same list.\qed

\clearpage
\section{From weighted edges to projectors}\label{app:projectors}

Consider a simple bipartite graph with at least one edge and maximum
degree at most three.  Each edge $e=ij$ carries a qubit effect
\[
  h_e=\tfrac12(\id+u_e R_e),\qquad R_e=R_iR_j,\quad R\in\{X,Z\},
  \qquad 0<\abs{u_e}\le\tfrac12 .
\]
The two ends use the same Pauli letter $R$, but different edges at a
vertex may use different letters.  The coefficients belong to a fixed
finite set of rationals.  Write $e_{\mathrm{in}}$ for the minimum eigenvalue
of the uniform mean of these effects.  Let $a,b$ be its
rational cuts, with $3/8\le a<b\le5/8$ and $b-a\ge g$ for a fixed
rational $g>0$. Fix an integer $s_0\ge1$ with $1/(128s_0)\le g/24$.

We give a deterministic conversion with two choices of output.  The first
uses one rank-two projector per edge of a simple bipartite graph of
maximum degree at most three.  The second allows rank-two pairs and
rank-six triples, has degree at most two, and has no two checks meeting
in more than one qubit.  Both use finite sets of real rational projectors.
For either choice the output mean $K$ satisfies
\[
 \begin{aligned}
 e_{\mathrm{in}}\le a &\ \Longrightarrow\ e(K)\le A,
 & A&=z^2\left(\frac{13}{192}-\frac{g}{24}\right),\\
 e_{\mathrm{in}}\ge b &\ \Longrightarrow\ K\succeq B\id,
 & B&=z^2\left(\frac{13}{192}+\frac{g}{24}\right).
 \end{aligned}
\]
The dyadic $z>0$ will depend only on $g$.  We first analyze the
projectors on a graph with $M_{\rm p}$ edges, one path per edge.
In \S\ref{proof:calibration} we set $M_{\rm p}=3M$ to obtain the fixed cuts above.

\subsection{Subdividing edges and grouping checks}

Orient the edges by a fixed rule.  For $e=ij$ insert two private qubits
$p,q$ to form the path $i,p,q,j$.  On the middle edge put
\[
 F_{pq}=\ket{11}\bra{11}
   +\tfrac12(\ket{01}-\ket{10})(\bra{01}-\bra{10}).
\]
Its two orthogonal summands are rank-one projectors.  Set $a_p=1$ and
$a_q=-u_e$.  At the $i$ end put the projector
\[
 P_p(z)=\frac{1}{1+a_p^2z^2}
 \begin{pmatrix}
    a_p^2z^2\id & a_p z R_i\\
    a_p z R_i & \id
 \end{pmatrix},
\]
in the computational basis of $p$.  Use $P_q(z)$ at the other end,
with $a_q,R_j$ in place of $a_p,R_i$.  Indeed, the column with blocks
$a_pzR_i,\id$ has Gram matrix $(1+a_p^2z^2)\id$, so its range
projector is precisely $P_p(z)$ and has rank two.  The same holds at
$q$.  These three checks per path give the first output.  The private
qubits have degree two and are new on each path, so the graph stays
simple and no old degree changes.  Since each path has odd length,
the original bipartition extends over all paths.

For the second output consider every old vertex of degree three.
Two of its incident end checks use the same letter $R$ there.  Choose
such a pair by a fixed rule and replace it by the single check
\[
  P_p+P_r-P_pP_r=\id-(\id-P_p)(\id-P_r),
\]
where $p,r$ are the respective private qubits and the argument $z$ is
suppressed.  The two checks commute: in either eigenspace of $R$ at
the vertex they act on separate private qubits.  Each then has rank one
on its own qubit, as does its complement.  The product of complements
has rank one in each of the two sectors, giving rejection rank six
on the three qubits.

Every private qubit still belongs to one middle and one end check.
Each old degree is now at most two.  End checks based at distinct old
vertices are disjoint, and those at one vertex meet only there.  The
two private qubits in a group come from different paths, so no middle
check meets a group twice.  Middle checks are mutually disjoint.

Let $h_{\rm grp}$ be zero for the first output and the number of grouped vertices
for the second.  There are $M_{\rm p}$ middle checks, $2M_{\rm p}-2h_{\rm grp}$ separate end
checks and $h_{\rm grp}$ groups.  Write $H(z)$ for their unnormalized sum and
$D=3M_{\rm p}-h_{\rm grp}$ for their number.  In calculations with $H(z)$ we expand each
group into two end terms and a negative product; these three summands
still occupy just one slot in the mean.

\subsection{The private vacuum and the quadratic coefficient}

Put $n_p=\ket{1}\bra{1}_p$ and let $N=\sum_p n_p$ count excitations
over all private qubits.  Write $Q_{\mathrm{priv}}$ for the projector onto
their all-zero vector and $Q=\id\otimes Q_{\mathrm{priv}}$, leaving the old
qubits, called the data, unrestricted.  We identify compressions to
$Q$ with operators on the data.  At $z=0$ we have
\[
 \begin{aligned}
 D_e&=n_p+n_q+F_{pq},\\
 D_0&=H(0)=\sum_e D_e-\sum_{(p,r)\ \mathrm{grouped}} n_p n_r
       \succeq \tfrac12 N .
 \end{aligned}
\]
Indeed, $2n_pn_r\preceq n_p+n_r$ and the grouped pairs are disjoint
as sets of private qubits.  Since also $D_0Q=0$, the kernel projector
of $D_0$ is $Q$.  The subtractions vanish on the entire one-excitation space.
On the part with the excitation on path $e$, in the order $10,01$,
the matrix and its inverse are
\[
  \frac12\begin{pmatrix}3&-1\\-1&3\end{pmatrix},
  \qquad
  J_1=\frac14\begin{pmatrix}3&1\\1&3\end{pmatrix}.
\]

Let $Q_e=\ket{00}\bra{00}_{pq}$ and let $J_e$ invert $D_e$ on
the orthogonal complement of $Q_e$ and vanish on $Q_e$.  Define
\[
 V_e=a_p R_i X_p+a_q R_j X_q,\qquad
 S_e=J_eV_eQ_e-Q_eV_eJ_e .
\]
Here $V_e$ is the derivative at zero of the sum of the two end terms.
On $\ket{11}$ the eigenvalue of $D_e$ is three, and on one excitation
the eigenvalues are one and two.  Thus $\norm{J_e}=1$.  The only
nonzero blocks of $S_e$ between the vacuum and its complement are
$J_eV_eQ_e$ and its negative adjoint.  Hence $S_e$ is anti-Hermitian
and $\norm{S_e}=\norm{J_eV_eQ_e}\le\norm{V_e}\le2$.
Color the edges greedily with at most five colors:
each edge meets at most four others.  In a fixed order of the colors
let $U(z)$ be the product of the layers of gates $\exp(-zS_e)$.
Within each layer the four-qubit supports are disjoint.

Expand at zero:
\[
 U(z)^*H(z)U(z)=D_0+zG_1+z^2G_2+z^3G_3+E_4(z).
\]
For $A_1=U'(0)=-\sum_e S_e$ we have
\[
 H'(0)Q=\sum_e V_e Q,\qquad
 (D_0 A_1+H'(0))Q=0 .
\]
In fact, differentiating a negative product leaves a number projection
on the other private qubit, which kills the vacuum.  Each $V_eQ$
creates one excitation on $e$, where $D_0$ acts as $D_e$ and
$A_1Q$ has component $-J_eV_eQ$.

The direct quadratic coefficient of $H(z)$ compresses to
$\sum_e(a_p^2+a_q^2)\id$.  Indeed the vacuum block of $P_p(z)$ is
$a_p^2z^2\id/(1+a_p^2z^2)$.  A product of grouped end terms compresses
to the product of their vacuum blocks since their private qubits
are distinct, so its first contribution is of degree four.
Terms involving $U''(0)$ vanish on compression because $D_0Q=0$.
The remaining contribution from the rotation is
\[
 \begin{aligned}
 &Q\bigl(A_1^*D_0A_1+A_1^*H'(0)+H'(0)A_1\bigr)Q\\
 &\hspace{2em}=-QA_1^*D_0A_1Q
       =-\sum_e QV_eJ_eV_eQ .
 \end{aligned}
\]
The excitation spaces of different paths are orthogonal and preserved
by $D_0$, even for paths sharing a data qubit.  On each path the
response subtracted from the direct coefficient is therefore
\[
 \begin{pmatrix}a_pR_i & a_qR_j\end{pmatrix}
 J_1\begin{pmatrix}a_pR_i\\a_qR_j\end{pmatrix}
 =\tfrac34(a_p^2+a_q^2)\id+\tfrac12 a_pa_qR_iR_j .
\]
Using $a_pa_q=-u_e$ gives the data operator
\[
  QG_2Q=\mathcal W,\qquad
  \mathcal W=\sum_e\left(\frac{1+u_e^2}{4}\id+\frac{u_e}{2}R_e\right).
\]
Finally, private parity $\prod_p Z_p$ sends $H(z)$ to $H(-z)$ by
conjugation.  It negates each $S_e$ because $J_e$ preserves excitation
number and $V_e$ changes parity.  Hence it sends $U(z)$ to $U(-z)$
without changing the layer order.  Parity acts trivially on the vacuum,
so $QG_1Q=QG_3Q=0$.

\subsection{Proof of Proposition~\ref{prop:projectors}: control away from the vacuum}
\label{proof:projectors}

\begin{proof}
Put $x=\tr(D_0\omega)$, so $\tr(N\omega)\le2x$.  We first bound the
linear term by a multiple of $x$, not of $\sqrt{M_{\rm p}x}$.  Before including
the negative products, path $e$ contributes
\[
  V_e+[S_e,D_e]
\]
to $G_1$.  Other generators commute with $D_e$, which acts only on
this path's private qubits.  The displayed operator annihilates $Q_e$
on the right since $D_eJ_eV_eQ_e=V_eQ_e$, and on the left by
Hermiticity.  Its norm is at most $2+2\cdot2\cdot3=14$.
Its absolute expectation is thus at most $14\tr((n_p+n_q)\omega)$,
using $\id-Q_e\preceq n_p+n_q$.

For a group on paths $e,f$ the contribution from $-P_pP_r$ is
\[
 -P_p'(0)n_r-n_pP_r'(0)-[S_e,n_p]n_r-n_p[S_f,n_r].
\]
Only these two generators meet the private number projections.
Each term kills the joint vacuum of $p,r$ on both sides: for example,
the commutator on path $e$ leaves $n_r$ untouched.  The sum of the
norms is at most $1+1+4+4=10$, so the absolute expectation of this
contribution is at most $10\tr((n_p+n_r)\omega)$.
Paths partition the private qubits and
groups use each of them at most once.  It follows that
\[
   \abs{\tr(G_1\omega)}\le24\tr(N\omega)\le48x .
\]

For higher orders retain the separate middle terms, end terms and
negative products, $3M_{\rm p}+h_{\rm grp}\le4M_{\rm p}$ pieces in all since the $h_{\rm grp}$ groups
use $2h_{\rm grp}$ of the $2M_{\rm p}$ end terms.  Each piece starts on at most four
qubits.  In conjugating a piece, trace its support backwards
through the layers, retaining only gates meeting the current support
and adjoining all their sites.  The other gates cancel.  At each layer
the size grows by at most a factor of four, so the resulting cone uses
at most $4+4^2+\cdots+4^5\le b_{\rm cone}$ gates, where $b_{\rm cone}=4^6$.
Conversely, from a private qubit the forward traversal reaches at most
$4^5$ sites.  Each site belongs to at most four initial pieces: at an
old vertex there are at most three end terms and one negative product,
and at a private qubit at most one term of each kind.  Thus each private
qubit belongs to at most $b_{\rm cone}$ cones.

For a series $\sum_j T_jz^j$ use the bound $\sum_j 2^{-j}\norm{T_j}$,
which is submultiplicative by convolution.  For an end term the
numerator and the geometric series for the reciprocal denominator
give at most
\[
  (1+1/2+1/4)/(1-1/4)\le3 .
\]
The bound is at most nine for a product, one for a middle term and
$\exp(\norm{S_e}/2)\le\exp(1)<3$ for a gate or its inverse.
Consequently the bound per conjugated piece is at most
$H_{\rm cone}=9\cdot3^{2b_{\rm cone}}$.  For $0\le z\le1/4$, all degrees from four on
cost at most $(2z)^4H_{\rm cone}$ per piece, giving
\[
  \norm{E_4(z)}\le64H_{\rm cone}M_{\rm p}z^4 .
\]

In degree $j=2$ or $3$, let $T$ denote one conjugated piece's
coefficient.  From it subtract its compression to the vacuum of the
private qubits in its cone, extended by the identity on those qubits.
The difference $T^\circ$ is Hermitian, of norm at most
$2\cdot2^j H_{\rm cone}\le16H_{\rm cone}$.  For the local vacuum projector $P$ it
satisfies $PT^\circ P=0$.  Put $y=\tr((\id-P)\omega)$.  The excited
diagonal block costs at most $\norm{T^\circ}y$, and Cauchy--Schwarz
bounds each cross block by $\norm{T^\circ}\sqrt{y(1-y)}$.  Hence
\[
  \abs{\tr(T^\circ\omega)}
  \le16H_{\rm cone}\bigl(y+2\sqrt{y(1-y)}\bigr)\le48H_{\rm cone}\sqrt y .
\]
For each degree, $\id-P$ is bounded by the sum of number projections
in that cone, so the incidence bound gives
$\sum y\le b_{\rm cone}\tr(N\omega)\le2b_{\rm cone}x$.  The extended compressions sum
to $\mathcal W$ in degree two and zero in degree three, tensored with the
private identity.  Summing the differences by Cauchy--Schwarz costs at
most
\[
  48H_{\rm cone}(z^2+z^3)\sqrt{4M_{\rm p}\cdot2b_{\rm cone}x}
  \le C_2z^2\sqrt{M_{\rm p}x},\qquad C_2=100b_{\rm cone}H_{\rm cone} ,
\]
where $z\le1/4$ and $b_{\rm cone}=4^6$.  This estimate allows overlapping
cones and arbitrary correlations.

For $z\le1/96$, completing the square gives
\[
 (1-48z)x-C_2z^2\sqrt{M_{\rm p}x}
 \ge \tfrac12 x-C_2z^2\sqrt{M_{\rm p}x}
 \ge -\tfrac12 C_2^2 M_{\rm p}z^4 .
\]
Together with the tail estimate this proves the first inequality with
$C=64H_{\rm cone}+C_2^2$.  For the second, the state before rotation is supported
on $Q$, so only the quadratic compression and the tail contribute.
Unitarity makes the lower bound valid on the entire output space;
taking a ground state of $\mathcal W$ for $\rho$ gives the upper bound on the
minimum.
\end{proof}

\subsection{Calibrating the uniform mean}\label{proof:calibration}

Use the original $M$ edges once. The minimum of their part of $\mathcal W$ is
$c_{\rm quad}+M(e_{\mathrm{in}}-1/2)$, where
$c_{\rm quad}=\sum_e(1+u_e^2)/4$. Indeed the interaction on each edge
is $h_e-\id/2$. For the midpoint $\mu=(a+b)/2$ this gives
\[
  \frac M8\le C_0:=c_{\rm quad}+M(\mu-1/2)\le\frac{7M}{16},
\]
using $M/4\le c_{\rm quad}\le5M/16$ and the interior cuts.

Add $2M$ isolated $X$ edges. Each contributes
$\lambda(u)=(1-u)^2/4$ to the minimum for $u>0$.
These contributions add on the entire space: each summand is bounded
below by its minimum and a product attains their sum. Only the original
vertices can be cubic. Hence the number of paths is $M_{\rm p}=3M$, while the
printed denominator is $D=9M-h_{\rm grp}$ with
$0\le3h_{\rm grp}\le2M$. Both are known before calibration. The amount
$Y=13D/192-C_0$ to be supplied by the isolated edges satisfies
\[
 2M\lambda(1/2)=M/8<73M/576\le Y
 \le93M/192<2M\lambda(1/128).
\]
Here the lower bound uses $D\ge25M/3$. This is where the interior
condition on the input cuts matters.

Start every isolated edge at $1/2$. Replace the first
\[
 p=\floor{\frac{Y-2M\lambda(1/2)}
                  {\lambda(1/128)-\lambda(1/2)}}
\]
by $1/128$. Since $0\le p<2M$, there is a next edge. Increase its
cost by as much of the remaining budget as possible, using the grid
$u_j=(s_0+j)/(128s_0)$, $0\le j\le63s_0$. Find the least $j$ for
which the resulting sum does not exceed $Y$, by binary search.
The choices include both endpoints and $\abs{\lambda'(u)}\le1/2$.
The unspent amount $\xi$ therefore satisfies
\[
  0\le\xi\le1/(256s_0)\le g/48\le gM/16,\qquad
  \lambda_{\min}(\mathcal W)=13D/192+M(e_{\mathrm{in}}-\mu)-\xi .
\]
This holds even at $M=1$.

Choose $z=2^{-j}$ with the least nonnegative $j$ satisfying
$z\le1/96$ and $3Cz^2\le g/16$, for the absolute $C$ in
Proposition~\ref{prop:projectors}. Thus $z$ exceeds half of
$\min(1/96,\sqrt{g/(48C)})$. With $3M$ paths the quartic error
is at most $z^2gM/16$. On either side of the promise the displacement
from the midpoint before these two errors was at least $gM/2$
in quadratic units. Consequently
\[
 \begin{aligned}
 e_{\mathrm{in}}\le a &\ \Longrightarrow\
 \lambda_{\min}(H(z))\le z^2(13D/192-3gM/8),\\
 e_{\mathrm{in}}\ge b &\ \Longrightarrow\
 \lambda_{\min}(H(z))\ge z^2(13D/192+3gM/8).
 \end{aligned}
\]
Divide by the actual $D\le9M$. This gives the claimed cuts,
strictly between zero and one, with gap $z^2g/12=\Theta(g^2)$.
The constant is uniform in the list length and the grouping count.
The two rows may use different isolated-edge weights. Both use the
same grid, letters and tilt; no repetition of the weighted graph is needed.

\section{Lower locality or degree}\label{app:easy}

\begin{proof}[Proof of Theorem~\ref{thm:easy}]
We partition the active sites into blocks of bounded size and discard
only checks crossing between blocks.  The key point is to keep the
original denominator $m$, so that each discarded occurrence costs at
most $1/m$ in energy.  Fix an integer $B\ge\max\{2,q\}$ and a rational
$\tau$ such that
\[
  \frac{2}{B}<\frac{\gamma}{4},\qquad 0<\tau<\frac{\gamma}{4}.
\]
Set aside the sum $c$ of the scalar checks on empty supports.  Use the
declared supports of all other occurrences, counting repetitions.

At locality one, take a block for each active site and sum all checks
there.  At degree at most one, the nonempty supports are disjoint, so
we may take each as a block.  Neither partition discards any check.

Now suppose locality and degree are both at most two.  Form the
multigraph on active sites with one edge for each two-site occurrence.
Unary checks stay with their sites.  Two parallel edges exhaust the
degree at both ends and hence form an entire component.  The remaining
components are isolated vertices, paths and simple cycles.  Keep every
component of at most $B$ vertices intact.  On a longer path or cycle
of $s$ vertices, follow the path or cyclic order, taking consecutive
blocks of $B$ vertices except possibly for a shorter last block.
Break ties in the choice of start and direction by site label.
The numbers of crossing edges are respectively
\[
  \ceil{s/B}-1=\floor{(s-1)/B}\le \frac{s-1}{B},
  \qquad
  \ceil{s/B}\le \frac{2s}{B}.
\]
The path has $s-1$ edges and the cycle has $s$.  Summing over components,
the number $t$ of discarded occurrences is at most $2m/B$.

In all three cases let $F_X$ be the unnormalized sum of the $m_X$
retained checks in block $X$, extended to the whole block by identities.
With the block operators extended by identities to the remaining sites,
write $H_0=(c\id+\sum_X F_X)/m$.  Then
\[
  0\preceq H-H_0\preceq \frac{t}{m}\id,
  \qquad
  e(H_0)=\frac{c+\sum_X\lambda_{\min}(F_X)}{m}.
\]
Indeed, each block minimum bounds its contribution from below on every
state, and a tensor product of block ground states attains the sum.
This formula includes a list consisting solely of scalars.

To approximate a block minimum in dimension $n\le d^B$, enumerate the
nonzero vectors $z\in(\Q+\ii\Q)^n$ whose real and imaginary coordinates
are multiples of $\delta=\tau/(16qd^B)$ in $[-2,2]$.  Compute
\[
  f_X=\min_z\frac{z^*F_Xz}{z^*z}.
\]
For a unit ground vector $u$ of $F_X$, rounding each real and imaginary
coordinate to the nearest grid point gives
\[
  \norm{z-u}_2\le \sqrt{2n}\,\delta/2\le \frac{\tau}{4q}.
\]
Thus $z\ne0$, and $v=z/\norm{z}_2$ satisfies
$\norm{v-u}_2\le 2\norm{z-u}_2$ by the reverse triangle inequality.
For any retained check $0\preceq h\preceq\id$ on this block,
\[
  \abs{v^*hv-u^*hu}
  \le \tfrac12\norm{vv^*-uu^*}_1
  \le \norm{v-u}_2.
\]
For the first inequality subtract $\id/2$ from $h$ inside the trace;
for the second expand the difference as $(v-u)v^*+u(v-u)^*$ and use
the trace norm of a rank-one matrix.  Consequently
$0\le f_X-\lambda_{\min}(F_X)\le m_X\tau/(2q)$.

The estimate $\widehat e=(c+\sum_X f_X)/m$ therefore satisfies
\[
  e(H)-\frac{t}{m}\le \widehat e
  \le e(H)+\frac{\tau}{2q},
\]
since $\sum_X m_X\le m$.  Its error is strictly less than $\gamma/4$.
As $b-a\ge\gamma$, comparison with $(a+b)/2$ separates the two
promised cases, including $e(H)=a$ and $e(H)=b$.

Finally, let $N_{\mathrm{bit}}$ be the original explicit input length.
Only the at most $qm$ site labels appearing in the list need be
processed.  Sorting the labels and traversing the components take
polynomial time in $N_{\mathrm{bit}}$.  For fixed $q,d,\gamma$ the block
dimensions and the number of grid vectors per block are constant.
The quotients use exact rational arithmetic, with no square roots.
Even for unrelated input denominators, their product has bit length
$O(N_{\mathrm{bit}})$ and clears the input fractions.  The finitely many
matrices $zz^*/(z^*z)$ need only a further constant common denominator.
Thus the sums, minima and final threshold comparison all take
polynomial bit time.  These cases cover every strict coordinatewise
predecessor of either $(2,3)$ or $(3,2)$ in locality and degree.
\end{proof}

\section{Proof of Theorem~\ref{thm:normal}: one list, one denominator}\label{app:assembly}

\begin{proof}
Set $J=\ceil{1/\gamma}$ and $\delta=\gamma/16$. Apply
Proposition~\ref{prop:relocation} once. The direct branch and the sampled
branch give the same guarantees on arity, degree, declared supports and
real signed tables, with $m_1=m$ or $rTm$ respectively. In either case
$m_1\le rTm$ and $m_1/\Delta\le n_1\le 2km_1$. The intermediate cuts obey
\[
 a_1=a+25\eta,\qquad b_1=b-11\eta,\qquad
 b_1-a_1\ge28\eta=7\delta .
\]
They are inside the unit interval. The degree and support certificates
hold regardless of whether the tape gives a correct energy comparison.

Feed that signed record to Proposition~\ref{prop:weighted}.
With $c$ the rounded shift and $M$ the realized edge count, the cuts are
\[
 a_2=\tfrac12+\frac{m_1(a_1+\delta/2)-c}{2MB_0},\qquad
 b_2=\tfrac12+\frac{m_1(b_1-\delta/2)-c}{2MB_0}.
\]
The two margins together consume $\delta$, leaving at least
$6\delta=24\eta$ before normalization. The cuts lie in $[3/8,5/8]$
and are separated by at least $g=3\gamma/(128LB_0)$.
We use this lower bound, not the tape-dependent difference.

Appendix~\ref{app:projectors} now applies to these very edges. Use the
common grid of spacing $1/(128s_0)$. At the chosen tilt the two cuts
are $A=z^2(13/192-g/24)$ and $B=z^2(13/192+g/24)$.
The graph before subdivision has $9\ell_0+4M$ sites, counting every
idle sign, and $3M$ edges. Subdivision adds $6M$ sites; the merge
uses only those already present. Thus
\[
 \#\text{qubits}=9\ell_0+10M\le89Lm_1,\qquad
 \#\text{checks}=9M-h_{\rm grp}\le72Lm_1.
\]
We used $\ell_0\le Lm_1$ and $M\le8\ell_0$. The sharper count in
\S\ref{sec:cost} uses the individual bounds on $n,p,f$.
The number of fair bits is the sum in that section: a touched band
has peak at most $m$, and each original support meets at most $q$
bands.

Given $H_1,\gamma$, the deterministic suffixes are independent of $r$
and share the weighted graph. Let $K_0(w),K_1(w)$ be the two means
printed on the same tape $w$. On NO inputs both operator bounds hold
whenever $H_1(w)\succeq b_1\id$, so Proposition~\ref{prop:relocation} gives
\[
  \Pr_w[K_0(w)\succeq B\id\ \land\ K_1(w)\succeq B\id]\ge1-e^{-rm}.
\]
No union bound is needed, even for a row chosen after the draw.
On YES inputs $e(K_i(w))\le A$ for every row and tape; witnesses may depend on $i,w$.
\end{proof}

\subsection{Binary cost and total parsing}\label{sec:encoding}

For definiteness encode a natural number in binary, low bit first,
marking each bit by a preceding one and terminating with a zero.
Zero has no payload bits. A rational is a sign bit followed by the
magnitude of its numerator and its positive denominator in reduced
form; zero has positive sign. Write the number of sites and their
dimensions, the slot count, each slot, then the two cuts. A slot gives
its arity, zero-based addresses and a dense row-ordered matrix, real
component first. The first declared site is the least significant
coordinate in the mixed-radix basis index.

A parser rejects noncanonical and truncated fields, trailing bits,
wrong counts, repeated or out-of-range addresses within a slot, and
dimension, locality or cut violations. It first compares every count
with the remaining input length before any loop of that length.
The fixed local dimensions bound the local table size. Test Hermiticity
and all principal minors of the table and of its complement exactly;
this checks both semidefinite inequalities. None of these tests needs
the ground energy. On rejection request no coins and print
one central bond on two qubits with the family cuts $A,B$. This is
legal in both formats and uses a table already in the alphabet.

\emph{The three programs.}
Write $[x]$ for the bit framing just described. A uniform call consists
of the framed concatenation of the format bit, the framed binary digits
of $r$, the rational $\gamma$ and the instance string $x$, followed by
the unframed random tape. The counter and sampler use format bit zero.
The counter needs no tape; it returns a validity bit followed by as
many ones as the number of bits requested. On a valid body the sampler
returns the canonical intermediate string. The printer repeats that
same computation on the same bits and applies the deterministic suffix.
No test of the energy promise or of success on the tape occurs.
All parsing and tape access are sequential or use repeated scans.

Put $N=\abs{x}$ and let $n_\gamma$ be the bit length of $\gamma$.
The programs compute $r+J$ internally from the binary header, not from
a supplied time allowance. We charge a polynomial in
$N+r+J+n_\gamma+1$; in particular this is not a polynomial in
$\log r$ and $\log J$. For fixed $r,\gamma$ the header can instead
be prefixed internally, giving programs on the body alone and the
same metered tape. An explicit valid list has $m\le N$.

\emph{Bounds on numbers and scans.}
The slot count in \S\ref{sec:result} satisfies $T\le26k/\gamma^2$.
For $q\ge2$ the width in \S\ref{sec:bands} is $W=O_k(J)$, so
$\Delta\le2^{O_k(J)}$. For $q=1$ the cap is one.
The levels are $O_k(\log(2m))$. Even the
unsuccessful comparisons in the level scan of
Appendix~\ref{app:relocation} use exponents only $O(m)$; evaluate
the powers by multiplication and compare exactly. Shift scores use
polynomially many rational operations on the actual incidence lists.
Enumerate only used blocks and copies, never every integer up to
$\Delta$ or $R$. The two passes and the incidence orientation inspect
polynomially many slots. For example, each splice removes one active
edge. Saving its two indices and direction bits allows expansion in
reverse order; storing the entire history is polynomial.

At fixed $k$ the word schedule has fixed length. Work in
$\Q(\sqrt2)$ with two rational coordinates, including when a coefficient
depends on the header. A vanishing element has both coordinates zero,
so discarding initial zero words and combining fields need no oracle.
Each successive integer scale uses only fixed powers, sums and products
of numbers with $O_k(J)$ bits. This bound includes $B_0$, the mesh
denominator, the matching resolution and the inverse of the guaranteed
weighted gap in magnitude. It does not bound the spelling of the
original cuts or of $\gamma$.

\emph{Approximating real coefficients.}
Use rational approximants of absolute error $2^{-p}$ on request.
For a sum of $s$ terms it suffices to ask for $p+s$ bits and add
exactly. For a product of two inputs with magnitudes plus one bounded
by $2^u,2^v$, request $p+u+v+1$ bits from each. The bounds $u,v$
can themselves be taken as two plus the binary numerator lengths of
approximations at precision zero. For a nonzero denominator with
$\abs{x}\ge 1/B'$ and $B'$ a positive integer of bit length $w$,
use $p+2w+2$ bits: the approximant $y$ satisfies
$\abs y\ge\abs x/2$, and the inverse error is at most
$2(B')^2\abs{x-y}$. Exact mode indices distinguish the vacuum, on
which the reduced inverse is zero. The gap and port estimates in
Appendix~\ref{app:weighted} supply all other denominator floors.

For the sine or cosine of $j\pi/N'$ we first reduce the integer $j$
modulo $2N'$. This keeps the angle in $[0,2\pi)$ without changing
the value. The arctangent series at $1/2,1/3$ give $\pi/4$
by addition, with geometric error. For angles of modulus at most ten,
the Taylor remainder is bounded by $10^n/n!$ at order $n-1$, which
decays geometrically after a fixed offset. These rational calculations
cost polynomial time in the requested precision and index lengths.
The two factors $\sqrt{2/N'}$ in a transition combine to $2/N'$.
For $\sqrt2$ one may use twice the cosine at $\pi/4$.

A nonzero vacuum-to-mode transition changes labels only on the one
or two chains touched by its insertion. For the cubic response scan
the modes at the two ends of the product, at most four indices before
testing spectator equalities; evaluate the middle entry between these
two tuples. Even an implementation that scans all bridge indices
and tests all spectator coordinates is polynomial: each actual chain
length is bounded by twice the number of pair occurrences plus one.
No matrix indexed by all spin strings or by all tuples of modes is
formed. The precision rules above are composed to fixed depth at
fixed $k$. Rational sums may use the product of the denominators,
whose bit lengths add. Thus all temporary lengths and scan counts are
polynomial in the stated time parameters.

\emph{Uniform alphabet and gap.}
Binary search for the one adjustable edge uses $O(\log(2s_0))$
comparisons. For the tilt, try dyadic powers successively; if
$2^{-j}\le11g$, adding $j$ to the first successful exponent for
the test $33Cz^2\le1/16$, $z\le1/96$, suffices. Since
$\gamma\ge1/J$ and $B_0\le2^{O_k(J)}$, we have
$g\ge2^{-O_k(J)}$. Thus the tilt exponent is $O_k(J)$ and
$B-A=z^2g/12\ge2^{-O_k(J)}$.

Use all multiples of $1/(128s_0)$ in $[-1,1]$ as a finite
superset of possible weights. Include the central bond and all
single and grouped tables formed with either axis and the resulting
tilts, also allowing the fixed weights $1/2,1/4$. Before choosing $r$,
restrict this finite set to real positive semidefinite idempotents.
Every printed table survives: the format requires real idempotents,
and each local effect is positive semidefinite. No enumeration is needed.
Each entry uses a fixed number of rational operations, including the
eight-term matrix product for a group. Numerator and denominator lengths grow
by at most their sum plus a constant per operation; reduction to lowest
terms cannot enlarge them. Thus each framed real component takes
$O_k(J)$ bits independently of the input length and $n_\gamma$.
One constant works for this bound and the inverse gap exponent.
The printer computes the entries it needs directly.

\Needspace{13\baselineskip}
\subsection{Comparing the slot counts}\label{sec:slot-comparison}

For $q=d=2$ and $\gamma=1$, the sampling branch uses $T=50$ slots per
occurrence per register. The earlier fixed-parameter construction in
the companion library charges every binary degree level to its copy
budget. With $k=2$, $\eta=1/64$ and $p_{\rm old}=\eta/(2k)=1/256$
its level parameter is
\[
 b_0=1+\floor{\log_2\ceil{2k^3(2/p_{\rm old})^{k-1}(3^k/\eta)^2}}=32 .
\]
This gives width $w=k^2 b_0/\eta=8192$ and copy allowance
$C_{\rm old}=2^{w+1}k=2^{8194}$. The two slot requirements are
$16C_{\rm old}/\eta^2=2^{8210}$ and $2(1+2k)^2/\eta^2=204\,800$.
The earlier schedule takes the larger. Thus the number of slots per
occurrence per register falls by a factor of $2^{8210}/50$, about
$2\,470$ orders of magnitude.

\section{Proof of Corollary~\ref{cor:equivalence}: composing reductions}\label{app:equivalence}

We require bounded error as in \S\ref{sec:result}: success at least
$1/2+\eps$ for fixed $\eps>0$, not merely the ``constant non-zero probability'' mentioned
after \cite[Conjecture~1.3]{aav}. In the notation of \cite[Definition~1.1]{aav}, for a sum of $m$
Hermitian contractions $L_i$, use $(\id+L_i)/2$ in our mean.
A sum threshold $t$ becomes $(1+t/m)/2$, so the relative promise gap
is halved. Thresholds outside $[-m,m]$ that exclude a case by the norm
bound alone permit a fixed instance of the remaining case.
Conversely our effects are Hermitian contractions and our thresholds
scale by $m$ in the sum convention. We specify rational entries and
cuts throughout.

\begin{proof}
Suppose $\qpcp$ holds. Fix a witnessing family and take the two
formats, alphabet and cuts of Theorem~\ref{thm:normal} for this family.
For any QMA promise problem take a polynomial-time reduction to the
family, called the prefix. Let $\eps\in(0,1/2]$ be its advantage and choose
an integer $r\ge1$ with $2^{-r}\le\eps/2$. Apply the parser and then
the selected conversion using fresh coins. A uniform quantum algorithm
can sample these coins and perform the classical computation. All
prefix outputs have polynomial length, including unsuccessful ones.

On a YES input the probability of a correct final output is at least
$1/2+\eps$. On a NO input, sum over all correct prefix strings $y$,
with $m(y)\ge1$. Without conditioning away any failures this gives
\[
 \sum_{y\ {\rm correct}}\Pr[Y=y]\bigl(1-e^{-rm(y)}\bigr)
 \ \ge\ (1/2+\eps)(1-e^{-r})\ \ge\ 1/2+\eps/2 .
\]
Malformed, wrong-case and unpromised strings receive no credit in these
lower bounds. The choice of $r$ may depend on the prefix but changes
neither the alphabet nor the cuts.

In either row the identical output string satisfies the corresponding
qubit restriction with gap floor $B-A$. In turn, a reduction witnessing
$\qpcp_{(k,\Delta)}$ already witnesses $\qpcp$: take $q=k$, $d=2$
and the same gap floor, and forget the degree bound.
\end{proof}

\subsection{A consequence for decision algorithms}

Suppose $\qpcp$ holds and a $\mathsf{BQP}$ solver for either endpoint
covers the delivered gap $B-A$, not just some larger gap. For any
$\mathsf{QMA}$ language let $\alpha>0$ be the reduction's advantage.
By repetition reduce the solver's error on promised outputs to at most
$\alpha/2$. Counting every failed reduction as an error still leaves
success at least $1/2+\alpha/2$. Amplifying this constant bias
gives $\mathsf{QMA}\subseteq\mathsf{BQP}$, and the reverse inclusion
uses no proof.

\clearpage
\section{Proof of Corollary~\ref{cor:queries}: measured proof queries}
\label{app:queries}

We fix $t\ge1$ before choosing the language. The verifier queries one
proof adaptively and measures each query index \cite[\S3, Definitions~4--5
and Remark~1]{bhw}. Buhrman, Helsen and Weggemans allow a choice of
universal gate set. Here both the verifier and the reduction use
$H,S,T,X$, CNOT and Toffoli.
We combine the measured-query decomposition \cite[Lemma~5]{bhw} with
the maximally mixed state trace bound at the start of \cite[Lemma~8]{bhw}.

\subsection{A local effect for a joint event}

A polynomial-time classical generator given $x$ produces its verifier.
For a length-uniform family it can hardcode $x$ with $X$ gates on
zeroed work qubits. The proof is an arbitrary state of $p_0$ qubits,
with $p_0$ polynomial in $\abs x$. The verifier measures at most
$\min(t,p_0)$ indices, then a decision bit. Gates touch only work and
previously selected proof qubits. A repeated or out-of-range index
selects the least unused proof qubit; legal histories are unchanged.

We pad the proof to $p=\max(p_0,t)$ qubits. Ignoring the padding takes
a marginal even for entangled proofs. For each history $s$ we complete
the resolved set to size $t$ with the least unused indices. This gives
a set $S(s)$ without any further queries.

The map $K_s$ on the padded proof adjoins zeroed work qubits, applies
the circuits and outcome projections for $s$, and projects onto rejection.
No proof qubit outside $S(s)$ is touched. Thus $K_s^*K_s$ is a positive
effect on $S(s)$ extended by identity. Since we measure the indices,
we add effects, not amplitudes. Let $E_S$ be the sum of the local
effects with $S(s)=S$, in increasing wire order. Unreachable sets
contribute zero. There are $M$ sets, each supporting a space of
dimension $D_t$:
\[
  M=\binom pt,\qquad D_t=2^t,\qquad
  E=\sum_{\abs S=t} E_S\otimes\id_{\bar S}\preceq\id .
\]
For every proof state $\rho$, $\tr(E\rho)$ is its rejection
probability. In particular $\lambda_{\min}(E)\le1/3$ in the YES case
and $E\succeq(2/3)\id$ in the NO case.

\subsection{Estimating all entries without conditioning}

For each $S$ we run the verifier on known probes, with zeros outside
$S$. A trial scores one if the verifier rejects and the completed
set of resolved indices $S(s)$ equals $S$; otherwise it scores zero.
On a local unit vector $v$ this joint event has probability $\bra v E_S\ket v$.
We never divide by $\Pr[S(s)=S]$. The probes are the $D_t$ basis
vectors and, for $i<j$, the vectors
\[
                  (\ket i+u\ket j)/\sqrt2,\qquad u=1,\ii.
\]
Subtracting the average of the two diagonal probabilities gives
$\operatorname{Re}(u(E_S)_{ij})$, hence the real part for $u=1$ and
the \emph{negative} imaginary part for $u=\ii$. We use the observed
frequencies and fill the opposite triangle by conjugation. This gives
a Hermitian matrix $G_S$ over $\Q+\ii\Q$.

Put $\tau=1/(24M)$ and $\xi=\tau/(4D_t)$. With
$N=\ceil{\log_2(24MD_t^2)}/(2\xi^2)$ independent trials per probe,
the probability that any frequency differs by more than $\xi$ from
its mean is at most
\[
                     2MD_t^2\exp(-2N\xi^2)\le 1/12
\]
by Hoeffding's inequality and a union bound. Here $1/(2\xi^2)$ is
an integer. On the simultaneous success event each off-diagonal error
has magnitude at most $2\sqrt2\,\xi<\tau/D_t$. The maximum absolute
row sum gives $\norm{G_S-E_S}\le\tau$ for every $S$.

\subsection{A fixed gap in a uniform list}

Set $F_S=G_S+\tau\id$ and let $F$ denote the sum after extension to
all $p$ qubits. On the event above,
\[
  0\preceq F_S-E_S\preceq 2\tau\id,\qquad
  E\preceq F\preceq E+\tfrac1{12}\id .
\]
Since each term acts on $t$ proof qubits, its normalized trace is
unchanged by extension. With ordinary traces on the indicated spaces,
\[
  \sum_S\tr(F_S)=D_t\,2^{-p}\tr(F)\le 13D_t/12<C_t,\qquad C_t=2D_t.
\]
We test positivity by all local principal minors and check the trace
cap $C_t$ exactly. If either test fails, the reduction returns a fixed
legal instance of the requested format. We count this branch as a failure.

For each nonzero $F_S$ we print
\[
       u_S=\ceil{\frac{M\tr(F_S)}{C_t}}\quad\text{copies of}\quad
       \frac{M F_S}{C_t u_S}.
\]
Each copy is a positive contraction since
$\norm{F_S}\le\tr(F_S)$. The number of copies is at most
$M+(M/C_t)\sum_S\tr(F_S)\le2M$. We fill the remaining slots with
zeros, even if all the $F_S$ vanish. The mean is exactly $F/(2C_t)$.
Its two promised cuts and gap are
\[
     a=\frac{5/12}{2C_t},\qquad b=\frac{2/3}{2C_t},\qquad
     b-a=\frac1{8C_t}=\frac1{16D_t}.
\]
Indeed, a YES witness costs at most $1/3+1/12=5/12$ for $F$, and on
NO inputs $F\succeq E\succeq(2/3)\id$ on the same estimation event.
The trace budget prevents the number $M$ of sets from entering the gap.

\subsection{Uniform reduction and output convention}\label{sec:query-implementation}

We apply Theorem~\ref{thm:normal} with $(q,d,\gamma)=(t,2,1/(16D_t))$,
fresh coins and $r=2$. Thus the alphabet and final cuts depend on $t$,
not on $x$ or the verifier. On a successful estimate the conversion is
correct on every YES tape, and on NO inputs fails with probability at
most $e^{-2m}$ for $m=2M$. In either case exact success is at least
$(11/12)(1-e^{-2})>17/24=2/3+1/24$.

For fixed $t$, $M$ and $N$ are polynomial in $\abs x$. Frequencies have
denominator $N$ and the remaining local arithmetic involves constant-size
matrices. Thus the $MD_t^2N$ verifier runs, exact tests and output writing
take polynomial time. The probes use Hadamard, phase and reversible
basis changes. We store measured indices in fresh registers to control
later gates without recombining histories. Reversible classical
processing and fresh fair bits complete the uniform circuit.

For another gate set, suppose a uniform polynomial-time implementation
of the \emph{whole reduction} approximates its classical output law
within $1/24$ in total variation. The probability of a correct output
then drops by at most $1/24$ and remains above $2/3$. Approximating
the verifier alone could lower acceptance from exactly $2/3$ to
below the cut.

For the fixed-width output in \cite[Definition~7.2.5]{weg}, use an
outer encoding: a self-delimiting length, that many canonical instance
bits, then zero padding to the reduction's polynomial output width.
The padding is outside the payload parsed in \S\ref{sec:encoding}.
For $m'$ output slots, the sum convention of \cite[Definition~3]{bhw}
writes the same mean as $\sum_j P_j/m'$ with unchanged cuts. The
alphabet is for the $P_j$, not the scaled summands. Equivalently,
use $\sum_j P_j$ with cuts $m'A_t,m'B_t$ for the relative-gap
convention of \cite[Definition~3.1.2]{weg}.

The final gap may depend on $t$. Successful outputs can require different
witnesses, so a fixed-output argument for containment in $\mathsf{QCMA}$
does not follow from the reduction.
\hfill$\square$

\Needspace{20\baselineskip}
\bibliographystyle{amsalpha}
\bibliography{references}
\end{document}